\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,booktabs}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\im}{\operatorname{im}}
\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\ab}{\mathrm{ab}}
\newcommand{\gen}{\mathrm{d}}
\newcommand{\Ker}{\operatorname{ker}}
\newcommand{\Out}{\operatorname{Out}}

\newcommand{\rk}{\operatorname{rank}}

\newcommand{\one}{\mathbf{1}}
\hypersetup{pdftitle={Sharp index bounds for random generators of iterated wreath products},pdfauthor={Zirun Nie}}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\begin{document}
\begin{center}
{\fontsize{19bp}{23bp}\selectfont\bfseries Sharp index bounds for random\\ generators of iterated wreath products\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 20 December 2026
\end{center}
\noindent\textbf{Abstract.}
A random pair of automorphisms of the binary rooted tree loses a quadratic number of bits at depth $n$. We determine the leading term. For prime cyclic local groups it oscillates with $\log_p n$, and its random multiplier is the eventual number of vertex orbits. Prescribing the first generator to be the adding machine gives the least possible leading term. The estimate is uniform in the number of generators, including the transition from quadratic to linear loss. For $k\ge C_p(1+\log n)^3$ generators we give the exact minimum at depth $n$. At each change of slope the fluctuations have a discrete limiting law. The calculation rests on identifying the constraints on relation derivatives as products of shift sums in sibling subtrees. We also prove that a prescribed finitely generated pro-$p$ group acting freely on the boundary and independent Haar elements generate their free pro-$p$ product almost surely. In particular the binary adding machine belongs to a free pro-$2$ group of rank two and full dimension, answering a question of Sidki recorded by Abért. For arbitrary transitive local groups of bounded degree we give matching order bounds in terms of the number of nonperfect levels.

\section{Generation bounds for groups acting on rooted trees}\label{intro}
At the first $n$ levels of the binary tree, the full automorphism group has order $2^{2^n-1}$. Summing the local swaps separately on each level gives a quotient of order $2^n$. Thus two generators miss at least $n-2$ bits. There is a better place to use the same observation. For $n\ge2$ go down to the last level with at most $n/2$ vertices. There are more than $n/4$ vertices there. At each vertex the stabilizer in the free group on the two generators has rank at most $1+n/2$. Its section still has to account for nearly $n$ independent level sums. These losses occur in separate factors of the level kernel. Together they cost order $n^2$ bits.

Our first theorem gives a matching upper bound for a random pair. For a general sequence the role of $n$ is played by the number of levels that contribute a nontrivial abelian quotient. Arbitrarily long runs of perfect groups between such levels cost nothing in the order of the bound.

Let $G_j\le\operatorname{Sym}(X_j)$ be transitive, with $2\le d_j=|X_j|\le D$. The vertices at level $j$ are the words in $X_1\times\cdots\times X_j$. Put $v_0=1$ and $v_j=\prod_{i\le j}d_i$. At every vertex of depth $j-1$ the permutation of the next letter can be chosen freely from $G_j$. This defines the groups $W_n$ through depth $n$ and their inverse limit $W$. Thus $W_0=1$ and $W_{j}=G_j^{v_{j-1}}\rtimes W_{j-1}$, with the preceding group permuting the factors. Throughout, $\log$ has base two. Put
\[
 m(n)=\#\{j\le n:G_j\ne G_j'\},\qquad
 L_n=\log|W_n|=\sum_{j=1}^n v_{j-1}\log |G_j|.
\]
For an infinite sequence of independent Haar elements let $H_{n,k}$ be the subgroup of $W_n$ generated by the first $k$ restrictions, and put $\Delta_{n,k}=\log[W_n:H_{n,k}]$.

\begin{theorem}\label{main}
There are positive constants $c,C,B$, depending only on $D$, with the following properties. For every $t\ge1$,
\begin{equation}\label{sharp}
 \Prob\left\{\exists\, n\ge1,\ k\ge2:
 (k-1)\Delta_{n,k}> C t^B(1+m(n))^2\right\}\le C e^{-ct}.
\end{equation}
For every choice of the generators, if $2\le k\le c m(n)$, then
\begin{equation}\label{lower}
 (k-1)\Delta_{n,k}\ge c m(n)^2.
\end{equation}
Both statements apply to finite sequences of local groups as well.
\end{theorem}

The following form includes dependence across trees. In a forest of $r$ trees the $i$th tree may have its own sequence and height $N_i\in\mathbb N\cup\{\infty\}$. At depth $n$ use $n_i=\min(n,N_i)$ and write
\[
 P_n=\prod_{i=1}^r W^{(i)}_{n_i},\qquad m_* (n)=\max_i m_i(n_i).
\]
Take a random first column $X$ with Haar marginals and arbitrary joint distribution. Independently of $X$, take independent columns $Y_2,Y_3,\ldots$ of product Haar law. Define $\Delta_{n,k}$ using the first $k$ columns in $P_n$.
\begin{theorem}\label{forest}
In this setting,
\[
 \Prob\left\{\exists\, n\ge1,\ k\ge2:
 (k-1)\Delta_{n,k}> C(rt)^B(1+m_*(n))^2\right\}\le C e^{-ct}.
\]
\end{theorem}

For example, two columns can have the form $(x,\ldots,x)$ and $(y_1,\ldots,y_r)$ on copies of one tree. The estimate also bounds the logarithm of the index of any subgroup containing the sampled columns, even one selected after seeing them. For $r=1$ integration of the tail gives $\E\Delta_{n,k}\le C_D(1+m(n))^2/(k-1)$.

\subsection*{The leading term for prime cycles}
Here is what happens in the opening example. Write $x$ for the binary adding machine and $y$ for a Haar element. For $n=2^a$, the subgroup generated by $x,y$ loses $(2/3+o(1))n^2$ bits almost surely. For $n$ near two thirds of the next power of two, the coefficient rises to $3/4$. At each of these depths even a pair chosen specifically for that depth has to pay the same leading cost. Replacing $x$ by a second random element can multiply the cost by an integer. The integer counts orbits.

Fix a prime $p$ and take all local groups to be the regular cyclic group $C_p$. Write $\Gamma_p$ for this $W$. A \emph{full cycle} in $\Gamma_p$ induces a single cycle on each level. The adding machine, which adds one to the digits starting at the root, is an example. For this group use the base-$p$ loss
\[
 D_{n,k}=\log_p[W_n:H_{n,k}].
\]
For $u\in\mathbb R$ put $u_+=\max(u,0)$. The function governing the loss is
\begin{equation}\label{cost}
 F_p(n,k)=(n-k)_+ +(p-1)\sum_{j\ge0}p^j\big(n-(k-1)p^j\big)_+ .
\end{equation}
One way to read the sum is to put $s=p^j$. On an orbit of size $s$ the $k$ generators give $ks$ directed edges. There are $(k-1)s+1$ independent cycles. The term in \eqref{cost} counts, to leading order, the missing coordinates in $s$ copies of a level-sum test, repeated for $p-1$ powers of the child shift minus the identity. To add the costs at different levels one must control how a relation that vanishes in one test enters the next. This is the purpose of Sections~\ref{sec:relations}--\ref{sec:profile}.

\begin{theorem}\label{profile}
For every $n\ge1$, $k\ge2$ and every $k$-tuple in $W_n$, writing $l=k-1$,
\begin{equation}\label{best}
 D_{n,k}\ge F_p(n,k)-C_p(1+n/l)\log(2+n/l).
\end{equation}
Take a sequence of independent Haar elements of $\Gamma_p$, or prescribe its first element to be any fixed full cycle and take the rest independently with Haar law. Let $A_k$ be the limiting number of orbits of the first $k$ elements on the levels. Almost surely all these limits are finite and
\begin{equation}\label{near}
 \big|D_{n,k}-A_k F_p(n,k)\big|
 \le C(\omega)(1+n/l)\big(\log(n+2)\big)^B
 \qquad(n\ge1,\ k\ge2),
\end{equation}
where $B$ depends only on $p$ and $C(\omega)<\infty$. For a prescribed full cycle $A_k=1$ for every $k$. For Haar sampling $A_k=1$ for all sufficiently large $k$ almost surely.
\end{theorem}

Thus a single sequence starting with a prescribed full cycle comes within the error in \eqref{near}, up to a constant, of the minimum over all tuples at every depth and length. For fixed $k$, put $R=p^{\lceil\log_p(n/l)\rceil}$ and $\xi=lR/n$. For $n\ge k$, summing the geometric series gives
\[
 F_p(n,k)=Rn-k-l\frac{R^2-1}{p+1},\qquad
 \frac{l F_p(n,k)}{n^2}=\xi-\frac{\xi^2}{p+1}+O_k(n^{-2}).
\]
The accumulation set of $\xi$ is $[1,p]$, by rounding $lp^j/u$ to integers for $1<u<p$ and taking limits at the endpoints. Hence the accumulation set of $l D_{n,k}/n^2$ is almost surely
\begin{equation}\label{interval}
 A_k\left[\frac p{p+1},\frac{p+1}4\right].
\end{equation}
If $k/n\to\alpha>0$, the limit of $D_{n,k}/n$ is instead
\[
 (1-\alpha)_++(p-1)\sum_{j\ge0}p^j(1-\alpha p^j)_+ .
\]
Only a bounded set of summands can then contribute. The law of $A_k$ is given in Section~\ref{sec:profile}. In the linear regime one can ask for the entire loss, down to its last unit.

\begin{corollary}\label{introexact}
Fix $h\ge1$. Let $J$ be a compact subinterval of $(p^{-h},p^{1-h})$. Under either sampling law, almost surely for all sufficiently large $n$ and every $k$ with $k/n\in J$, the index loss equals the minimum over all tuples. Its value is
\[
 p^h(n-h)-(k-1)\left(1+\frac{p^{2h}-1}{p+1}\right)-1
  +\binom p2 \sum_{j=0}^{h-2}p^j(h-1-j)^2.
\]
\end{corollary}
This is a special case of Theorem~\ref{exactmin}, which determines the minimum even in the transition regions and allows $h$ to grow. At a change of slope, with $n-p^{h-1}k$ fixed, the excess over the minimum has a nondegenerate limiting law by Theorem~\ref{cornerlaw}.

\subsection*{Prescribing a group}
The question of whether one can keep the adding machine as a generator has a second aspect. A pair may have large finite images and still satisfy a relation in the pro-$p$ completion. Abért and Virág \cite[Corollary 4.3]{av} proved that the adding machine and a Haar element generate an abstract free group almost surely. Question~1 in Abért's list \cite{questions}, attributed there to Sidki, asks for a free pro-$2$ group containing the binary adding machine. We obtain it as the closed group generated by the same pair.

\begin{theorem}\label{coproduct}
Let the local groups be transitive finite $p$-groups of degrees at least two, with no upper bound on the degrees. Let $F\le W$ be closed and topologically finitely generated. Assume the action of $F$ on the boundary is free, that is, no nonidentity element fixes a ray. If $y_1,\ldots,y_r$ are independent Haar elements of $W$, then almost surely
\[
 \overline{\langle F,y_1,\ldots,y_r\rangle}\ \simeq\
 F\amalg_p \mathcal F_r .
\]
Here $\mathcal F_r$ is free pro-$p$ of rank $r$, and the isomorphism from the free pro-$p$ product fixes $F$ and sends the displayed free generators to the $y_i$.
\end{theorem}

The assertion means that every continuous homomorphism from $F$ to a pro-$p$ group extends uniquely and continuously after the images of the $y_i$ have been assigned arbitrarily. In particular the choice $F=1$ gives free pro-$p$ generation by a Haar tuple. For a full cycle $x\in\Gamma_p$, its closed cyclic group is $\mathbb Z_p$ acting freely on the boundary, since a nonzero $p$-adic exponent acts without fixed points on some level. Taking this $F$ and $r=1$ answers Sidki's question. By Theorem~\ref{profile} this free pro-$p$ subgroup has strong dimension one. Section~\ref{sec:marks} also gives a countable version with generators tending to the identity.

\subsection*{Related results}
For local translations of $\mathbb F_p$, $p$ prime, this is the group $\Gamma(p)$ of Abért and Virág. They proved full dimension for three random elements and for random lifts of three prescribed permutations \cite[Proposition 7.1 and Theorem 7.2]{av}. Their two-generator conjecture \cite[Conjecture 7.3]{av} follows from \eqref{sharp} with $m(n)=n$. Fariña-Asategui, Garaialde Ocaña and Uria-Albizuri constructed two-generator subgroups realizing all strong dimensions in that group \cite[Corollary E]{fgu}. Theorem~\ref{main} gives an unconditional Haar statement. Version 1 of this paper \cite{vone} proved the conjecture by a cycle argument for prime cyclic groups, with an upper bound exponential in $n$ for the logarithmic loss. Version 2 \cite{vtwo} introduced the bounded-degree argument of Sections~\ref{sec:orbits}--\ref{sec:limit}. Theorems~\ref{profile}, \ref{exactmin}, \ref{cornerlaw} and~\ref{coproduct} are new to this version.

Bondarenko \cite[Theorem 1]{bon} and Detomi and Lucchini \cite[Theorem 1]{dl} characterized finite generation of iterated permutational wreath products under different hypotheses. For bounded degrees it is equivalent to eventual perfection. In this case the criterion of \cite[Proposition 16]{dl} also gives positive finite generation, since the multiplicities in the local groups are bounded. The question for a prescribed small number of generators is different. The first group may itself need more than two generators. We prove that two random elements almost surely generate an open subgroup topologically, and quantify the loss when even finite generation fails.

\subsection*{Obstructions to decomposition at a fixed depth}
The free stabilizer at a vertex in an orbit of size $a$ has rank $1+(k-1)a$. To generate the section group with high probability one would like $a$ at least a large multiple of $(1+m)/(k-1)$. A horizontal cut chosen to make the smallest orbit this large can be very expensive elsewhere. We stop each orbit separately as soon as it reaches a threshold. An exponential bound for the total number of orbits controls the cost of this cut.

The second difficulty already occurs when an automorphism interchanges two children. Its square has conjugate sections at the two children. Separate surjectivity says little about the joint image. Even pairwise surjectivity misses the relation $x_1+x_2+x_3=0$ over a finite field. We first obtain a polynomial estimate at the shallow depths where the cut is made. It lets us move a sibling set using a permutation of small support. A second permutation isolates the difference of two individual siblings. Section~\ref{sec:iso} explains how such abelian information gives exact elements in a single derived group. This last step works for arbitrary groups.

\section{Sections, orbits and generators}\label{sec:orbits}
We use right actions, so that $(uv)^g=u^g v^{g|_u}$ and $(gf)|_u=g|_u f|_{u^g}$. Elements are specified by their local permutations. Under Haar probability the labels of a single element at distinct vertices are independent and uniform in their respective groups. This follows at every finite depth by counting assignments. Write $E=D!$ and allow $C,c$ to change from line to line, always depending only on $D$.

\begin{lemma}\label{basic}
For any finite tree group $U$ of the type above with local groups $G_1,\ldots,G_h$,
\[
 U^\ab\simeq\prod_{j=1}^h G_j^\ab,\qquad
 m(h)\le \log |U^\ab|\le m(h)\log E.
\]
The exponent of $U^\ab$ divides $E$. Every simple quotient of $U$ has order at most $E$.
\end{lemma}
\begin{proof}
At a step $G^\Omega\rtimes P$ the abelianization identifies the copies of $G^\ab$ by transitivity of $P$. The sum on the base, together with the quotient onto $P^\ab$, realizes all remaining classes. For a simple quotient the base either dies or maps onto the quotient. In the second case the images of its factors are normal in the quotient and at least one maps onto it. Induction proves the claims.
\end{proof}

\subsection*{Return words}
Let $F$ be free on $s\ge2$ letters acting on a finite orbit $O$ of size $a$. Denote the stabilizer of $i$ by $A_i$. If the letters act on a tree, the section at $i$ is a homomorphism $f_i:A_i\to U$ to the remaining tree group. Draw each positive letter edge once, retaining loops and parallel edges. A spanning tree gives a path $p_j$ from $i$ to $j$ with $p_i=1$. The words $p_j g p_{j^g}^{-1}$ for positive edges outside the tree form a free basis of $A_i$, of size $1+(s-1)a$. Indeed words in the stabilizer are reduced closed walks based at $i$, and collapsing the spanning tree gives their free generators.

If the edge labels in $U$ are independent uniform, fix the tree labels first. Each basis value is then an independent uniform label multiplied on either side by fixed transports. The same reasoning holds on an orbit of blocks with a prescribed permutation of the points in each block along every edge. Each independent label is now uniform in a prescribed coset of $U^b$, where $b$ is the size of a block.

Suppose that only the last $s-1$ letters have fresh labels. Use a spanning tree containing a maximal forest of the edges for the first letter $X$. If $X$ has $z$ cycles on $O$, exactly
\begin{equation}\label{fresh}
 (s-1)a-z+1
\end{equation}
independent uniform basis values remain from the other letters. For blocks, retain one of these words per occurring permutation as a reference, and multiply every other word by the inverse of the corresponding reference. Conditional on the reference values the resulting words fix the block pointwise and have independent uniform values in $U^b$. At most $b!$ samples are spent.

\begin{lemma}\label{orbits}
For a Haar pair on one tree let $K_j$ be the number of orbits at level $j$. There are constants $q,\eta>0$ such that
\[
 \E\sum_{O\text{ at } j}|O|^{-q}\le(3/4)^j,\qquad
 \E\exp(\eta\sup_j K_j)\le C.
\]
For the forest with a possibly dependent first column, except on an event of probability at most $Ce^{-ct}$, the sum of the $r$ suprema is at most $rt$. On the same event, after enlarging the exceptional set by at most $Ce^{-ct}$, at every level
\[
 j\ge C_0(t+\log r+\log R),\qquad R\ge2,
\]
all orbits in trees reaching that level have size at least $R$. Both conclusions persist after adding any number of columns.
\end{lemma}
\begin{proof}
Above a parent orbit of size $a$, the new orbits have sizes $a u_1,\ldots,a u_\ell$, where the $u_\nu$ are the orbit sizes of $a+1$ independent uniform elements of the next local group on $d$ letters. This follows by applying the return-word construction to the next local labels. The expected number of singletons is $d^{-a}$ by transitivity. Choose $q$ with $D2^{-q}\le1/4$. Then $\E\sum_\nu u_\nu^{-q}\le3/4$. A split requires all the elements to preserve some nonempty proper subset. Each such stabilizer is proper, so $\Prob(\ell>1)\le2^D 2^{-a-1}$.

Put $w(a)=1+C_1 a^{-q}$. For $C_1$ sufficiently large the two estimates give $\E\sum_\nu w(au_\nu)\le w(a)-a^{-q}$. For $0<\epsilon\le1$ the terms of degree at least two in $\prod_\nu(1+\epsilon w(au_\nu))$ total at most $C_2\epsilon^2\one_{\ell>1}$. For small fixed $\epsilon$ the expected product is at most $1+\epsilon w(a)$. Distinct parent orbits in a single tree use disjoint labels. Iteration bounds $\E(1+\epsilon)^{K_j}$ uniformly. Since $K_j$ is nondecreasing, the second assertion follows by monotone convergence. Jensen's inequality applied to the average over trees gives the first forest assertion.

For the last assertion first take $R=2^l$, $l\ge1$. The probability that at least one orbit is smaller at depth $j$ is at most $r2^{lq}(3/4)^j$. Sum over $j\ge C_0(t+\log r+l)$ and then over $l$. Rounding up to a power of two gives the stated simultaneous form after adjusting $C_0$. Adding generators coarsens orbit partitions.
\end{proof}

\begin{lemma}\label{derange}
Consider one parent orbit of the first two letters of size $a$ in a single tree, before revealing the next local labels. Except with conditional probability $Ce^{-ca}$, every child orbit $O$ above it has at least $\kappa |O|$ fresh samples in \eqref{fresh}, for a constant $\kappa>0$.
\end{lemma}
\begin{proof}
The mean number of fixed points of a uniform element of a transitive group is one. The identity fixes at least two, so the probability of a derangement is at least $1/E$. By the binomial tail bound, at least $a/(2E)$ of the first letter's local labels are derangements outside the stated exceptional event. Each child orbit projects onto the parent orbit, and hence has at least that many points moved by $X$. Subtracting the cycle count from the orbit size gives at least half the number moved. Use $|O|\le Da$.
\end{proof}

\subsection*{Subgroups of small index}
Write $\gen(P)$ for the minimum size of a generating set of a finite group $P$. We will need a bound for point stabilizers even when the action stops at different levels.

\begin{lemma}\label{genbound}
Let $P$ be a subgroup of index $2^b$ in a full forest through height $h$ with $r$ roots, allowing different terminal heights. At each depth the number of $P$-orbits is at most $r+Db$, and
\[
 \gen(P)\le C h\big(r+(h+1)b\big).
\]
\end{lemma}
\begin{proof}
At a transition let $K$ be the kernel of the projection of the next image of $P$ onto the previous one, embedded in the product of the local groups. Write $\beta$ for the logarithm of its index there. These increments sum to $b$. At most $\beta$ coordinates have a proper projection of $K$. A parent orbit where the projection is full has a single orbit of children, since the kernel acts transitively on each child set. Thus at most $D\beta$ orbits are gained.

In any subgroup of a product of finite groups, take a maximal set $T$ of coordinates on which the projection is full as a product. If the index is $2^\beta$, at most $\beta$ coordinates are omitted. Indeed, appending any omitted coordinate to $T$ costs a factor of at least two in index, and the kernel available in that coordinate can only shrink as other coordinates are appended.

Apply this observation to $K$ and let $B$ be the omitted coordinates. In the preceding image of $P$, the pointwise stabilizer of $B$ has index at most $D^{h|B|}$, since an element preserves each root. In the full preceding forest its log index is at most $b+h b\log D$. By the orbit bound already proved it has at most $r+D(b+h b\log D)$ orbits on $T$. Lift generators of the preceding image. Add elements of $K$ projecting on $T$ to generators supported at one representative of each of these orbits. Conjugation by words in the lifts supplies all factors on $T$, since the words fixing $B$ permute $T$ and act by isomorphisms on individual factors. Finally the kernel of projection on $T$ has order at most $E^{|B|}$ and needs at most $|B|\log E$ generators. Summing over the transitions proves the estimate.
\end{proof}

\section{Simple quotients and uniform generation}\label{sec:gen}
A proper subdirect product of finite groups either has a proper image on the product of the abelianizations or identifies two nonabelian simple quotients. To see this, project onto a smallest set of factors where the image is proper. It is subdirect between the last factor and the full product of the others. The elements supported on either side give normal subgroups of that side, and the subdirect relation identifies the two quotients. Pass to a simple quotient of this common nontrivial group. In the abelian case there is a relation on the abelianizations. In the nonabelian case just one of the commuting factors on the product side can map nontrivially, as their images are normal. We will use this argument also for two factors.

\begin{lemma}[A relation on one orbit]\label{simple}
Let $F$ be free of rank $s\ge2$ and fix an action on an orbit of size $a\ge2$. Suppose the sections on the positive edges are independent uniform elements of a finite group $U$. Fix two distinct points $i,j$ and epimorphisms $\alpha,\beta:U\to S$ onto a nonabelian simple group of order at most $E$. With probability at most
\[
 C\exp\big(C\log a-c(s-1)a\big)
\]
there exists a normal subgroup $M$ of $F$ fixing the orbit pointwise such that $\alpha f_i$ and $\beta f_j$ agree on $M$ and have image $S$ there. The subgroup $M$ may be selected after seeing the sections.
\end{lemma}
\begin{proof}
Put $q=1+(s-1)a$ and choose a fixed word $v$ sending $i$ to $j$. For $w\in A_j$, the value $f_i(vwv^{-1})$ is conjugate to $f_j(w)$ by the transport along $v$. Agreement on $M$ forces agreement on $A_i\cap A_j$. Indeed both values on a word in the intersection induce the same conjugation on the common image of $M$, and $S$ has trivial center.

If $\Ker\alpha\ne\Ker\beta$, the map $(\alpha,\beta)$ is onto $S^2$ by the two-factor argument. Thus $\alpha f_i$ and $\beta f_i$ are independent uniform homomorphisms on the free basis. For a fixed $\beta f_i$, the restriction of $\alpha f_i$ to $A_i\cap A_j$ is prescribed up to one inner automorphism, accounting for the transport. A subgroup of index at most $a$ needs at most $\log a$ additional generators to generate the ambient group, since each strict enlargement at least doubles the subgroup. There are at most $|S|^{1+\log a}$ possible extensions, out of $|S|^q$.

If the kernels coincide, $N=\Ker(\alpha f_i|_M)$ is normalized by $A_i$ and also by $v$, by the agreement and transport formula. Put $B=\langle A_i,v\rangle$. Its index in $F$ is at most $a/2$. Conjugation on $M/N\simeq S$ gives a homomorphism $B\to\Aut(S)$ whose restriction to $A_i$ is the inner action of $\alpha f_i$. Its projection to $\Out(S)$ kills $A_i$, giving at most $|\Out(S)|^{\log a}$ possibilities. Each has at most $|S|^{1+(s-1)a/2}$ lifts since $B$ is free of rank at most $1+(s-1)a/2$. Each lift determines $\alpha f_i$ by centerlessness. Dividing by $|S|^q$ proves the bound. Neither count enumerates the possible subgroups $M$.
\end{proof}

For distinct orbits there is a simpler estimate. Suppose the other orbit has been exposed and $p$ free basis values at $i$ are still independent uniform. Write $A_{ij}=A_i\cap A_j$ and let $L$ bound the orbit size of $j$. For fixed epimorphisms to any common simple quotient $S$, the probability of agreement on $A_{ij}$ is at most
\begin{equation}\label{other}
 |S|^{\log L-p}.
\end{equation}
Indeed the second homomorphism prescribes the first on a subgroup of index at most $L$. Each extension has probability at most $|S|^{-p}$. For nonabelian $S$ the same estimate applies to agreement onto $S$ on an arbitrary common normal subgroup, by the first paragraph of the proof.

\begin{proposition}[Uniform generation]\label{uniform}
For a finite tree group $U$ with $m$ nonperfect levels, $\gen(U)\le A(m+1)$. If $s\ge 2A(m+1)$, $s$ independent uniform elements generate $U$ except with probability $Ce^{-cs}$. For a product of $b$ such groups, possibly of different heights, the same probability estimate holds for $s\ge C b(1+\max m_i)$.
\end{proposition}
\begin{proof}
Consider the first unsuccessful extension of a generating tuple. At a step with preceding group $P=W_j$ on $\Omega$ of size $a=v_j$, condition on a fixed generating $s$-tuple of $P$. Let $G$ be the new local group. Map the free group $F$ on the tuple to the lifted group in $G^\Omega\rtimes P$, let $M$ be the kernel of the action on $\Omega$, and let $H$ be its image in $G^\Omega$.

\emph{Coordinate and nonabelian obstructions.}
At $i\in\Omega$ there are $q=1+(s-1)a$ independent samples in $G$. Failure to generate costs at most $C2^{-q}$, by counting proper subgroups of a group of order at most $E$. If $f_i(A_i)=G$ but $f_i(M)\ne G$, some simple quotient of $G$ factors on $A_i$ through the stabilizer $P_i=A_i/M$. By Lemma~\ref{genbound} its generator number is $O((j+1)^3)$, since $[P:P_i]=a\le D^j$. For fixed quotient $S$ the probability is at most $|S|^{C(j+1)^3-q}$ by counting homomorphisms from $P_i$. There are boundedly many quotient maps up to a fixed choice of representatives for groups of order at most $E$. Once all coordinates are full, Lemma~\ref{simple} controls the nonabelian relations. Summing over points and pairs gives $Ce^{-csa}$ for $s$ larger than a constant, using $a\ge2^j$.

\emph{Abelian obstructions.}
Put $A_0=G^\ab$. Suppose the image of $H$ in $A_0^\Omega$ is proper. It is a $P$-submodule. Choose a simple module quotient $\lambda:A_0^\Omega\to V$ killing it, by taking a maximal proper submodule containing it. In $V\rtimes P$ the generated group maps isomorphically onto $P$, so it is the graph of a crossed homomorphism $z:P\to V$, satisfying the cocycle identity. Its values on generators determine it. For each $\lambda$ there are at most $|V|^{\gen(P)}$ choices, and the probability of hitting any particular graph is $|V|^{-s}$. There are at most $|V|^{C}$ maps $\lambda$ for a fixed $V$ because a single copy of $A_0$ generates the domain as a $P$-module.

Here one must sum over $V$ uniformly in the height. Let $l$ be the smallest depth through which its action factors. The map $\lambda$ factors through the sums over the blocks at level $l$, since the kernel of the action through that level acts transitively inside each block. The possible isomorphism classes are composition factors of $A_0^{v_l}$, numbering at most $C D^l$. When $l>0$, the last local group at every vertex of level $l-1$ acts nontrivially on $V$, by minimality and transitive conjugacy. For each such vertex choose a vector in the image of its child coordinates moved by its local group. That group fixes all the other chosen vectors. All subset sums are distinct, as applying a moving element to a putative equality and subtracting shows. Thus $|V|\ge 2^{v_{l-1}}\ge2^{2^{l-1}}$. For $l=0$ use $|V|\ge2$. Summing over $l$ bounds the total abelian cost by $C2^{\gen(P)-s}$ provided $s\ge\gen(P)+C$. This cost occurs only at a nonperfect step.

\emph{Closing the induction.}
Induct on the height to prove the generator bound, with $A$ a large integer. At the $u$th nonperfect step, $\gen(P)\le Au$ by induction on the preceding height. For $s\ge A(m+1)$ the total failure probability is at most
\[
 C\sum_{j\ge0} e^{-cs2^j}
 +C\sum_{u=1}^m 2^{Au-s}.
\]
At $s=A(m+1)$ this is less than one for a sufficiently large fixed $A$, proving existence. At twice this threshold and beyond it is $O(e^{-c' s})$. The one-level argument uses only the preceding generator bound, so this induction starts at the trivial group.

For the product first require surjectivity in each factor. A remaining abelian obstruction is given by a nonzero homomorphism of the product to a cyclic simple group annihilating the samples. A nonabelian obstruction identifies two simple quotients. By Lemma~\ref{basic} there are boundedly many possible target groups. For each $S$ the number of tests is at most $(1+b^2)|S|^{A b(1+\max m_i)}$ and a given test costs $|S|^{-s}$. This proves the last assertion.
\end{proof}

\section{A polynomial bound at arbitrary depth}\label{coarse}
Our first pass through the forest allows a loss polynomial in the depth. Its role in the second pass will be limited to the short part of the tree above a cut.

\begin{proposition}\label{poly}
In the setting of Theorem~\ref{forest},
\[
 \Prob\{\exists n\ge1:\Delta_{n,2}>(Crnt)^B\}\le Ce^{-ct}
 \qquad(t\ge1).
\]
\end{proposition}

\subsection*{Normal subgroups and prefixes}
For a finite remaining tree group $U$ of height $h$, write $U(l)$ for its prefix of depth $l$, $K_l$ for the kernel of that projection, and $C_l=K_l'$. Thus $C_l$ is the product of the derived groups of the tails at level $l$. For $l\ge h$ set $U(l)=U$ and $K_l=C_l=1$. In this subsection $v_l$ counts vertices in this remaining tree.

\begin{lemma}\label{normal}
The following assertions hold.
\begin{enumerate}
\item If a normal subgroup of $U$ moves some vertex at level $l$, it contains $C_l$. For $l+2\le s\le h$ its image in $U(s)$ has order at least $2^{v_{s-2}}$.
\item For $l\ge0$, $[C_l,C_l]\ge C_{l+2}$.
\item There is an integer $e=e(D)$ such that every epimorphism $\theta:U\to U(s)$, $2\le s\le h$, satisfies
\[
 \theta(K_{s+e})\le\Ker(U(s)\to U(s-2)).
\]
\end{enumerate}
\end{lemma}
\begin{proof}
For the first assertion take an element $g$ in the normal subgroup moving a vertex $u$ at level $l$. Use $[x,y]=xyx^{-1}y^{-1}$. For $x,y$ supported at $u$, the commutator $[[x,g],y]$ equals $[x,y]$, since the translate of $x$ is supported at a different vertex. Conjugate to cover the level. Each two-level group is nonabelian, since a nontrivial permutation on the first level moves a nontrivial local action on the second. The $v_{s-2}$ two-level groups have independent supports, giving the order bound.

For the second assertion choose a vertex two levels below a given vertex of level $l$. The local two-level group moves it to at least two other vertices. Take $x,y$ supported at the chosen vertex and $g,t\in K_l$ translating their supports to two distinct other vertices. Then $[[x,g],[y,t]]=[x,y]$. This gives the claimed inclusion on every such vertex.

For the third assertion first observe that an abelian normal subgroup of $U(s)$ fixes level $s-2$. Otherwise, for an element $g$ moving a vertex there, the elements $[x,g]$ in the normal subgroup have arbitrary sections at that vertex as $x$ ranges over the two-level group. They fix the level, so the section is a homomorphism there, contradicting noncommutativity.

The image under $\theta$ of $K_{s+e}$, if nontrivial, is a product of $v_{s+e}$ commuting conjugate subgroups. If one is nonabelian, choose in each subgroup an element outside its center. All products using each chosen element at most once are distinct. Indeed an equality differing at one factor would put that factor's chosen element in the product of the other factors, which centralizes it and its entire subgroup. This gives at least $2^{v_{s+e}}$ elements, whereas $|U(s)|\le E^{v_s}$. Choose $2^e>\log E$. The image is therefore abelian and normal, giving the assertion.
\end{proof}

\subsection*{Stopping and fresh labels}
Fix $n,t\ge1$. We may assume $r\le 2^n$, since otherwise $\Delta_{n,2}\le rD^n\log E$ is polynomial in $r$. In each tree stop an orbit at its first level of size at least $R=\lceil A n(n+t)\rceil$ or at the prescribed end $n_i$, whichever comes first. The cut consists of the stopped vertices. All ancestors of a stopped vertex, except itself, form part of the exposed top. Call leaves with a nontrivial remaining tree \emph{active}. Let $L$ be the number of cut leaves. Always $L\le rD^n$, and on the orbit-count event of Lemma~\ref{orbits}, $L\le DRrt$. Indeed the children of one orbit form orbits of size at most $D$ times its size, and each stopped orbit has at least one orbit of descendants at the terminal level.

A specified stopped top is determined entirely by its interior labels. For a single tree, conditional on this top the remaining sections of both letters are independent uniform. In a forest the first column of another tree might disclose these sections. We use two separate experiments. For arguments using just one tree we condition on its own stopped top alone. For comparisons across the forest we expose all of $X$ and the stopped tops of the second letter. For fixed $X$ the event specifying these tops is a cylinder in the independent second-column labels. The unused second-column sections therefore retain their product law. We never condition on success of one experiment in proving the estimates for the other.

Write $F$ for the free group on the two letters and $M$ for the kernel of its permutation action on the cut. This is also the kernel of its action on the entire top. The number of interior vertices is at most $L$, since each has at least two children. Consequently $[F:M]\le E^L$. For active $i$ let $U_i$ be its remaining group, and write $f_i:A_i\to U_i$ for its section. We claim that, except with probability $Ce^{-c(n+t)}$, the following hold simultaneously.
\begin{enumerate}
\item For all active $i,j$, including $i=j$, $f_i(A_{ij})=U_i$.
\item For active points in distinct orbits the joint image on $A_{ij}$ is $U_i\times U_j$.
\item For distinct points of the same active orbit, form the directed graph with edges the translates of $(i,j)$ under $F$. If the weak component of $i$ has size at most $D$, the joint image on $A_{ij}$ is full.
\end{enumerate}

To verify the first two claims use Lemma~\ref{derange} at parents of crossing orbits, of size at least $R/D$. Test each potential parent within its own tree before exposing that level. There are at most $2rD^n$ vertices to consider. On the resulting good stopped data each active orbit of size $a$ supplies at least $\kappa a$ independent second-column samples. Fix $i,j$ and first use half of these samples at $i$ to generate $U_i$, at a cost $Ce^{-ca}$ by Proposition~\ref{uniform}. The threshold suffices since $m_i\le n$.

The need for the other half comes from restricting the stabilizer. If $f_i(A_{ij})$ is proper, then $B=f_i^{-1}(f_i(A_{ij}))$ is a proper subgroup of $A_i$ containing $A_{ij}$. There are at most $(1+L)^{1+\log L}$ candidates, by adjoining at most $\log L$ coset representatives. For a fixed candidate and the subgroup $T$ generated by the first half of the basis samples, $f_i(T)=U_i$ implies
\[
 f_i(B)=f_i(B\cap T)
\]
whenever $B$ is the full inverse image of its image. The right side is already known. Every coset of $B$ then meets $T$. Each unused sampled generator must land in a prescribed coset of this proper image, costing at most $1/2$ independently. This proves the first assertion. For the second, failure after the first assertion gives a common simple quotient by the two-factor argument. Expose the other orbit and apply \eqref{other}. The number of quotient maps to check is at most $\exp(C(n+1))$ by Proposition~\ref{uniform} and Lemma~\ref{basic}.

For the third claim use the single-tree experiment. The components partition the orbit into blocks. For a component of size $b\le D$ there are $a/b$ blocks. The return words at a block, after clearing permutations, give at least $1+a/b-b!$ independent samples in $U_i^b$. These generate except with probability $Ce^{-ca}$ by Proposition~\ref{uniform}. The words fix the entire component pointwise, giving the claim. In all three tests there are at most $(rD^n)^2$ pairs. In the first test the enumeration of overgroups costs $\exp(O((n+1)^2))$ only in the second half of the test. Increasing $A$ proves the asserted total estimate.

\subsection*{Moving a dependence to a closer pair}
For distinct active points put
\[
 N_{ij}=f_i(A_{ij}\cap\Ker f_j).
\]
This is normal in $U_i$ by the first assertion. For points in the same orbit write $U=U_i=U_j$. Say that $i$ depends on $j$ through depth $u$ if $N_{ij}$ fixes that depth. Equivalently, on $A_{ij}$ the section at $i$ through $u$ is obtained from the full section at $j$ by an epimorphism $U\to U(u)$. This follows by taking the quotient by the kernel of the latter section and using both surjections. Dependence passes to every translated directed edge by conjugation of sections, since prefix kernels are normal.

Suppose $i,j$ share a longest common prefix of length $l$. Within a weak component all vertices have that same prefix, since each edge joins vertices with equal prefixes of length $l$. If the component has size at most $D$, the third assertion rules out dependence at any positive depth. In a larger component, there is a directed simple path of length at most $D$ whose distinct endpoints have equal next digit. Indeed vertex transitivity on the orbit gives equal in- and out-degrees, so each weak component is strongly connected. Take two vertices with equal next digit and a shortest directed path between them. If it has more than $D$ edges, two of the first $D+1$ vertices repeat a digit.

Let $x,y$ be the endpoints and suppose dependence through $u$ holds on all edges. On the pointwise stabilizer of the path, triviality at $y$ implies triviality at $x$ through at least $s=u-D(e+2)$, provided $s\ge2$. In fact if a section on the right fixes depth $d$, project the edge epimorphism to depth $d-e$ and apply Lemma~\ref{normal}(3), losing at most $e+2$ levels. The first edge traversed backwards starts with a trivial section. The path stabilizer costs index at most $L^D$ inside $A_{xy}$, and the same bound holds after intersection with $\Ker f_y$. Hence $|N_{xy}(s)|\le L^D$, where parentheses denote the prefix image. If $2^{s-2}>D\log L$, Lemma~\ref{normal}(1) forces $N_{xy}$ to fix level $s-2$.

On a transitive orbit the partitions by common prefixes have equal cell sizes at each level. Moving to a strictly closer pair by the preceding procedure strictly refines the partition between the two relevant prefix lengths. Each strict refinement at least halves the cell size. Thus there are at most $\log L$ transfers. Taking
\[
 T=\big(D(e+2)+2\big)(1+\lceil\log L\rceil)
    +4+\left\lceil\log\big(D(1+\lceil\log L\rceil)\big)\right\rceil
\]
leads to a contradiction if dependence holds through $T$ and the remaining height is at least $T$. Therefore $N_{ij}$ moves a vertex by depth $T$ in every such target, also for distinct orbits by the second assertion.

\subsection*{Combining the sections}
Choose $s\ge T+2$ minimal with $2^{s-2}>L\log E$. Restricting from $A_{ij}$ to $M$ reduces the order of the image on any prefix by a factor of at most $E^L$. In a target of height greater than $s$ this gives a nontrivial image through depth $s$ for $f_i(M\cap\Ker f_j)$ by Lemma~\ref{normal}(1). This subgroup is normal in $U_i$, since $M\cap\Ker f_j$ is normal in $A_{ij}$ and $f_i(A_{ij})=U_i$. It contains $C_s$ by the same lemma. The argument with $A_i$ alone gives $f_i(M)\ge C_s$.

Set $w=s+2\lceil\log L\rceil$. Retain only targets of height greater than $w$, charging all other tails at their full order. For any fixed retained $i$, take the subgroups of $M$ killing one other retained coordinate each. The commutator of the subgroups killing lists $J_1,J_2$ kills their union. By Lemma~\ref{normal}(2), if both images at $i$ contain $C_l$, the new image contains $C_{l+2}$. Combining the lists in a balanced binary tree gives $C_w$ independently at each retained point. Empty lists use $M$.

The top contributes at most $L\log E$ bits of loss by counting labels. At each leaf the first $w$ levels cost at most $D^w\log E$, and the abelian quotients below them cost at most $D^w n\log E$ by Lemma~\ref{basic}. Equivalently, the product of all tails is a subgroup of index at most $E^L$ in $P_n$, and the intersection of the generated group with it is the image of $M$. Since $w=O(1+\log L)$, the loss is polynomial in $n,L$. Use the single orbit-count event for all $n$ and sum the other error probabilities $Ce^{-c(n+t)}$. This proves Proposition~\ref{poly}.

\section{Separating derived groups}\label{sec:iso}
Here is the algebraic reason for keeping two extra levels below a large orbit. Suppose, for example, that the image on the abelianizations contains every vector $(x,-x,0,\ldots,0)$ for the first two places. Lifting such a vector gives errors in the derived groups at all remaining places. We can correct those errors successively as long as we leave one place free. A second element, trivial in that last place, clears it in a single commutator.

\begin{proposition}\label{isolation}
Let $H\le\prod_{i\in I}U_i$ be a subdirect product of finitely many groups with full projections onto every pair. Suppose that for each $i$ there exists $j\ne i$ such that the image of $H$ on the abelianizations contains vectors supported in $\{i,j\}$ with arbitrary value at $i$. Then
\[
 H'=\prod_{i\in I}U_i'.
\]
\end{proposition}
\begin{proof}
For every $i$ and $S\subseteq I\setminus\{i\}$ we prove that elements of $H'$ trivial on $S$ project onto $U_i'$. Induct simultaneously for all $i$ on $|S|$. The empty case follows from surjectivity. For nonempty $S$, reserve $k=j$ if $j\in S$, and otherwise any $k\in S$.

Fix $x,y\in U_i$. Choose $a\in H$ lifting the given abelian vector with entry $xU_i'$. Multiplying by an element of $H'$ makes $a_i=x$ exactly. At every place in $S\setminus\{k\}$ the error lies in the corresponding derived group. Correct these places one at a time. At place $l$, use the induction hypothesis with target $l$ and forbidden set consisting of $i$ and the previously corrected places. Its size is at most $|S|-1$. Multiply by an element of $H'$ that cancels the current entry at $l$ and is trivial on that forbidden set. The remaining errors still belong to the derived groups, since every correction lies in $H'$.

Choose $b\in H$ with $b_i=y$ and $b_k=1$. Then $[a,b]\in H'$ gives $[x,y]$ at $i$ and is trivial throughout $S$. These commutators generate $U_i'$. Taking $S=I\setminus\{i\}$ gives the result.
\end{proof}

We now obtain the required vectors from a bound on the index of the top. Consider a cut with a collection of disjoint two-level blocks. A block consists of all grandchildren of its root, partitioned into sibling sets. Suppose that the top group $P$ preserves the family of blocks, and that every orbit of block roots has size at least $R$. The local actions are the prescribed transitive actions. Let $\mathcal{J}$ be the full group acting independently inside the two-level blocks and fixing the rest of the top. Suppose
\begin{equation}\label{pivot}
 [\mathcal{J}:\mathcal{J}\cap P]\le 2^b,\qquad R>D(1+b)^2 .
\end{equation}
The orbit of each sibling set also has size at least $R$, by projection onto block roots. Associate an abelian group to each leaf in the blocks, identical within each block and on translates. Use the induced left permutation action on this product, with the inverse permutation if necessary to pass from right to left.

\begin{lemma}\label{differences}
Let $V$ be a $P$-invariant subgroup of this abelian product projecting fully onto each block. For any siblings $i,j$ and any coefficient $x$ in their common group, $V$ contains the vector with entries $x,-x$ at $i,j$ and zero elsewhere.
\end{lemma}
\begin{proof}
In $\mathcal{J}\cap P$ choose a maximal full set of block coordinates as in Lemma~\ref{genbound}. At most $b$ blocks are omitted. For a prescribed sibling set $Q$ in a block $B$, some translate of $B$ belongs to the full set. In that translate prescribe a permutation moving the translated $Q$, and prescribe the identity at all other coordinates of the full set. Conjugating back gives $g\in \mathcal{J}\cap P$ moving $Q$ to a different sibling set in $B$ while acting on at most $1+\lfloor b\rfloor$ blocks. Conjugation preserves $\mathcal{J}$ because these are the full permitted local groups.

Let $\mathcal{J}_1\le \mathcal{J}$ act just on the last layer. Again at most $b$ sibling sets are omitted from a maximal full set for $\mathcal{J}_1\cap P$. For any list of at most $D(1+b)$ sibling sets, a uniform element of $P$ sends an expected number at most $D(1+b)b/R<1$ into the omitted set. Some translate therefore avoids it. Conjugating back, $\mathcal{J}_1\cap P$ projects fully onto that list.

As $v$ ranges over $V$, the vector $(g-1)v$ can be arbitrary on $Q$, since $V$ projects fully onto $B$ and $g$ moves $Q$ off itself. It vanishes outside the affected blocks. Choose $e\in \mathcal{J}_1\cap P$ taking $j$ to $i$ and trivial on the other sibling sets in those blocks. Apply $e-1$ to a vector whose restriction to $Q$ has $x$ at $j$ and zero elsewhere. This gives exactly the required difference.
\end{proof}

\section{The quadratic estimate}\label{sec:sharp}
\begin{proof}[Proof of Theorem~\ref{forest}]
First impose a finite common horizon $N$. For each value $m$ attained by $m_*(n)$ keep only the last $n\le N$ with that value. This suffices for every $k$, since restriction is onto and $\Delta_{n,k}$ is nondecreasing in $n$. Put $u=rt$ and $p=k-1$ in this proof.

\emph{A common event for all cuts.}
Apply Lemma~\ref{orbits} and Proposition~\ref{poly} to the first two columns. We may discard probability at most $Ce^{-ct}$ to have all their conclusions simultaneously. We also require the fresh-sample conclusion of Lemma~\ref{derange} for the first pair at every parent of size at least $R/D$ encountered at depths at most
\[
 h_0(R)=\lceil C_0(t+\log r+\log R)\rceil+2,\qquad
 R\ge A u^J,\quad R\in\mathbb N.
\]
For fixed $R$ a union bound over at most $2rD^{h_0(R)+1}$ potential parents costs $CrD^{h_0(R)+1}e^{-cR}$. This is summable with total $Ce^{-c't}$ for large fixed $A,J$. The tests are made in single trees before exposing the labels at the parents. The three estimates just obtained will be used through their consequences for each stopped top.

\emph{The cut.}
For a retained $n$ and any $k\ge2$, choose
\begin{equation}\label{cut}
 R=\left\lceil A\left(u^J+\frac{m}{p}\right)\right\rceil,\qquad
 h=\min(n,h_0(R)).
\end{equation}
Use the orbits of all $k$ columns. Stop at the first crossing of $R$ in each tree, or at $n_i$. Below a crossing include exactly two further levels in the top, stopping earlier if necessary at $n_i$. A crossing with at least one level still remaining after those two gives an active block $B$ of grandchildren. All other terminal leaves have trivial tails. Each orbit of active block roots has size $a\in[R,DR]$. Corresponding blocks have the same shape, the same size $b_B\le D^2$, and the same remaining group $U_B$ at each leaf. Write $L$ for the number of leaves, including terminal ones. On the common event,
\[
 L\le D^3 R u,\qquad \text{all cut depths are at most } h.
\]
Indeed the first pair alone provides the orbit-count and depth bounds. The crossing orbit contributes at most $DR$ points and each has at most $D^2$ grandchildren.

Let $P$ be the induced group of permutations of the stopped top, and let $P^*$ consist of the elements in the full forest $P_h$ preserving the cut and inducing an element of $P$. The generated group at $h$ lies in $P^*$, so
\begin{equation}\label{toploss}
 \log[P_h:P^*]\le b=(Cuh_0(R))^{B_0},
\end{equation}
by the first pair and Proposition~\ref{poly}, where $B_0$ is a fixed exponent. At depth $n$ the inverse image of $P^*$ is precisely the group inducing $P$ on the cut, with arbitrary remaining sections. Its kernel over $P$ is
$U=\prod_B U_B^{b_B}$.
If $M$ denotes the kernel of the stopped action of the free group $F$ on $k$ letters and $H$ its image in $U$, then
\begin{equation}\label{split}
 \Delta_{n,k}=\log[P_h:P^*]+\log[U:H].
\end{equation}
This use of an intermediate subgroup is necessary: the full forest need not preserve a cut of variable depths.

Two consequences of \eqref{toploss} are important. First $[\mathcal{J}:\mathcal{J}\cap P]\le2^b$ for the group in \eqref{pivot}, by realizing $\mathcal{J}$ with trivial sections below the cut. Second the pointwise stabilizer $P_{(B)}$ of the leaves of a block is generated by at most
\begin{equation}\label{stab}
 d_* = C h_0(R)\left(r+(h_0(R)+1)(b+C_D h_0(R))\right)
\end{equation}
elements. Indeed it is a quotient of the corresponding subgroup of $P^*$, whose index in $P_h$ is at most $2^b D^{D^2 h_0(R)}$. Apply Lemma~\ref{genbound}.

Any integer $J>10(B_0+2)$ suffices after increasing $A$. For $R\ge A u^J$, $u\le(R/A)^{1/J}$ and $h_0(R)\le C(u+\log R)$. Thus $(1+b)^2,d_*$ and $\log(rD^{h_0(R)})$ are each at most $\epsilon R$ for any prescribed $\epsilon>0$ if $A$ is sufficiently large. Also $m\le pR/A$. In particular \eqref{pivot} holds.

\emph{Surjectivity on each block.}
We estimate failure together with the stopped consequences above. We do not condition on the common event: the uniform-height estimate may have used labels below the cut. Expose all of $X$ and only the stopped top labels of the other columns. On a block orbit of size $a$, \eqref{fresh} gives at least $\kappa p a$ independent vectors with prescribed permutations. For $k=2$ this uses the parent test at the crossing, and for $k\ge3$ it follows from $(k-2)a+1\ge pa/2$. The blocks are indexed by their roots, and the prescribed permutations come from the two extra levels. After fixing references we have at least $\kappa' p a$ independent uniform samples in $U_B^{b_B}$ on words in the pointwise stabilizer $A_{(B)}$ in $F$. The words and their top images are fixed before these samples are exposed. They generate the full product except with probability $Ce^{-cpa}$ by Proposition~\ref{uniform}.

On generation, the projection of $H$ on this block is normal in the product. If proper, a simple quotient of the product factors on $A_{(B)}$ through $A_{(B)}/M=P_{(B)}$. For fixed maps to a simple group $S$ all the projected samples are then prescribed. Since $|S|\le E$, summing over maps costs at most
\[
 \sum_{S}|S|^{C_D(m+1)+d_*-\kappa' p a}\le Ce^{-cpa},
\]
by Proposition~\ref{uniform}, \eqref{stab} and the choice of constants. Here and below use one representative per isomorphism type of simple group of order at most $E$.

\emph{Ruling out common nonabelian simple images.}
Each active point orbit projects onto its block-root orbit, so has size at least $R$. For distinct point orbits the same exposure gives at least $\kappa''pR$ fresh samples at the first point. For $k=2$ use the parent test at the last top level, whose parent orbit has size at least $R$. The samples for distinct point orbits use disjoint fresh labels. Equation~\eqref{other} bounds the probability that two maps agree surjectively on $M$. For two points of a single orbit, discard the stopped data of every other tree and expose only this tree's stopped top, including no labels below it. Apply Lemma~\ref{simple} to the $k$ fresh sections per vertex. Its existential quantifier permits the actual $M$ to depend on the other trees. In both cases there are at most $\exp(C_D(m+1))$ choices of maps per pair by Proposition~\ref{uniform}. In the single-tree test impose only the local depth and orbit-size bounds. When counting these tests we may allow the larger deterministic bound $rD^{h_0(R)}$ for the number of points. Counting at most $(rD^{h_0(R)})^2$ candidate pairs in total absorbs all these factors into $Ce^{-cpR}$.

\emph{The cost below the cut.}
The image of $H$ on the abelianizations is $P$-invariant: conjugating permutes the vertices and contributes only inner automorphisms to the sections. It projects onto each block. Lemma~\ref{differences} supplies all sibling differences. Two leaves in different blocks therefore have full joint abelian image, by using a sibling of each inside its own block. Two leaves in one block already have full joint image. The exclusion of common nonabelian simple images and the two-factor argument give full joint projections for every pair. Proposition~\ref{isolation} now gives $H\ge\prod_B (U_B')^{b_B}$. If there are no active blocks this is vacuous. By \eqref{split} and Lemma~\ref{basic},
\begin{equation}\label{rawbound}
 \Delta_{n,k}\le b+D^3 u R m\log E
 \le C u^{J+1}\left(1+m+\frac{m^2}{p}\right).
\end{equation}
The sum of the exceptional probabilities in the block and pair tests over \emph{all} retained depths and $k$ is at most
\[
 C\sum_{m\ge0}\sum_{p\ge1}\exp(-cA(pu^J+m))\le C'e^{-c't}.
\]

\emph{Large tuples.}
For $p\le C_1 u(1+m)$, multiplying \eqref{rawbound} by $p$ gives the claim. Otherwise the $p$ independent columns after $X$ generate the full forest at the retained depth except with probability $Ce^{-cp}$ by Proposition~\ref{uniform}. For each $p$ there are at most $p$ such values of $m$, and $p>C_1t$. This contributes at most $C'e^{-c't}$ in total. Finally let $N$ increase to infinity. The events of any violation before $N$ increase, and the estimates are independent of $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
The upper bound follows by taking $r=1$. For the lower bound put $p=k-1$, $m=m(n)$ and $\alpha=1/(8D\log E)$. Suppose $2\le k\le c m$ with $c$ sufficiently small. Choose the first level $l$ with $v_l\ge\alpha m/p$. Then $v_l\le D\alpha m/p$ and $l\le\lceil\log m\rceil$. At any vertex there the stabilizer in the free group has rank at most $1+p v_l$. The section of the pointwise level kernel is contained in the image of that stabilizer. Its image on the remaining abelianization has log order at most $(1+p v_l)\log E$ since the exponent divides $E$. The available abelianization has log order at least $m-l$. For $m$ sufficiently large the difference is at least $m/2$. Multiplying indices over the $v_l$ independent factors of the ambient kernel gives $\Delta_{n,k}\ge \alpha m^2/(2p)$. Reducing $c$ ensures that the range of $k$ is empty for the finitely many small $m$.
\end{proof}

\section{Openness and Hausdorff dimension}\label{sec:limit}
For distinct elements of $W$ agreeing through exactly $n$ levels use distance $|W_n|^{-1}$. For a closed subgroup $H$ with finite images $H_n$, the level formula \cite{bs} gives
\[
 \dim_{\rm H} H=\liminf_{n\to\infty}\frac{\log |H_n|}{L_n}.
\]
Indeed the level cylinders meeting $H$ give a cover of cardinality $|H_n|$ and diameter at most $|W_n|^{-1}$. Conversely each such cylinder has Haar mass $1/|H_n|$ in $H$. For any positive exponent strictly below the lower limit this mass is at most the corresponding power of $|W_n|^{-1}$ at all sufficiently large depths. A nonsingleton set of diameter $|W_n|^{-1}$ lies in one such cylinder if it meets $H$, and singletons then have mass zero. Applying this bound to covers proves the reverse inequality. The dimension is called strong when the quotient converges.

\begin{corollary}\label{open}
A Haar pair in $W$ almost surely generates a subgroup whose closure $H$ has strong dimension one. If $m(n)\to\infty$, then almost surely
\[
 \log[W_n:H_n]\asymp m(n)^2
\]
for all sufficiently large $n$, with a deterministic lower constant and an almost surely finite upper constant. If $m(n)$ is bounded, $H$ is almost surely open. The lower rank and the probabilistic virtual rank of $W$ are both two in the latter case and both infinite in the former.
\end{corollary}
\begin{proof}
Theorem~\ref{main} gives the two index estimates, since the probability of needing an arbitrarily large multiplier tends to zero. Use $m(n)\le n$ and $L_n\ge2^n-1$ for dimension. Bounded indices stabilize and give an open subgroup: at and above the stabilization depth $H_n$ is the full inverse image of its projection there. Closedness gives the same statement in the limit.

We use the definitions of Klopsch, Vannacci and Veronelli \cite{kvv}. Probabilistic virtual rank is the least number of independent Haar elements whose closed generated subgroup is almost surely open. Lower rank is the least bound on the number of topological generators along a descending chain of open subgroups with trivial intersection. No open subgroup here is abelian, as it contains a full level kernel with a nonabelian two-level quotient. In the eventually perfect case take a Haar pair conditioned to lie in any prescribed open subgroup. Its closure is still almost surely open, since the conditioning has positive probability. Recursively choose such pairs inside the preceding open subgroup intersected with successive level kernels. This gives the required chain. In the other case \eqref{lower} precludes finite generation of $W$ or of any open subgroup, as adjoining finitely many coset representatives would generate $W$.
\end{proof}

For instance, take $C_2$ at the square-numbered levels and $A_5$ in its natural action elsewhere. The log index of a Haar pair is almost surely of order $n$ at depth $n$. With $C_2$ only at powers of two the order becomes $(\log n)^2$. With only finitely many such levels the index stabilizes. The same dimension conclusion holds for lifts of two prescribed permutations of any fixed number of identical trees with independent Haar sections below them. For at least two trees use a first symmetric group on the roots and condition on the two specified first permutations. This event has positive probability. A single tree requires no added level.

\begin{corollary}\label{antichain}
Let $V$ be an antichain of vertices of a single infinite tree, and let $P_V$ be the product of the full tree groups below these vertices. Two independent Haar elements of $P_V$, or of any open subgroup of $P_V$, almost surely generate a group whose closure in $W$ has strong dimension
\[
 \sum_{x\in V}v_{|x|}^{-1},
\]
where $|x|$ denotes depth. In particular every value in $[0,1]$ occurs as the strong dimension of a closed subgroup generated by two elements.
\end{corollary}
\begin{proof}
The cylinders of the antichain are disjoint, so the sum is at most one. At depth $n$ the contribution of $x$ with $|x|\le n$ to the log order of the product is $(L_n-L_{|x|})/v_{|x|}$. Divide by $L_n$ and apply dominated convergence. On each finite subcollection Theorem~\ref{forest} gives almost surely a loss $O((n+1)^2)$ in log order, allowing the constant to depend on the subcollection and sample. Take a countable increasing exhaustion and use the product as the upper bound. Conditioning gives the open-subgroup assertion. Finally order the letters at each level and subdivide $[0,1)$ into consecutive equal subintervals according to the successive letters. The maximal cylinders contained in $[0,\alpha)$ exhaust it for $0\le\alpha\le1$, giving the required antichain.
\end{proof}

\section{Relation derivatives and the cost of a level}\label{sec:relations}

We turn to the sharper estimate in Theorem~\ref{profile}. From here on we compose permutations from right to left, identifying a right action with the left action $g\cdot u=u^{g^{-1}}$. This preserves all indices and the sampling laws. Work over $\Fp$. Write $X(j)$ for the vertices at depth $j$, $V_j=\Fp^{X(j)}$ for the permutation module with its usual column vectors, and $l=k-1$. The local groups in Sections~\ref{sec:relations}--\ref{sec:corners} are $C_p$.

At depth $h\le n$, put
\[
 N=p^h,\qquad d=n-h,\qquad P=H_{h,k},\qquad b=\log_p[W_h:P].
\]
Let $g_i$ be the $k$ generators on the top $h$ levels. Abelianize the $N$ remaining copies of $W_d$. By Lemma~\ref{basic} each contributes $d$ level sums. Write these sums as a row at the \emph{target} of each section, obtaining $Y_i\in V_h^d$, an $N$ by $d$ matrix. In these coordinates multiplication is
\[
 (g,Y)(g',Y')=(gg',Y+gY').
\]
Write $K$ for the image in $V_h^d$ of the kernel of $H_{n,k}\to P$. Then
\begin{equation}\label{eq:abelcost}
 D_{n,k}\ \ge\ b+Nd-\dim K ,
\end{equation}
with equality precisely when this kernel contains $(W_d')^N$. For the lower bound in Theorem~\ref{profile} we need no assumption on this kernel.

\subsection*{Counting the available relations}
Let $U$ be the linear span of the matrices of $P$ on $V_h$. It is a unital algebra. We use Fox derivatives \cite{fox} evaluated in this algebra. For a word $w$ in letters $a_i$ write $\bar w$ for its image in $P$, and set
\[
 \partial_i(a_j)=\delta_{ij}I,\qquad
 \partial_i(uv)=\partial_i u+\bar u\,\partial_i v.
\]
We put $\partial_i 1=0$ and use $\partial_i(u^{-1})=-\bar u^{-1}\partial_i u$ for inverses. The rules respect cancellation. Equivalently one can use positive words throughout, since the groups in the finite calculation are finite. Let
\[
 L=\{(\partial_i w)_{i=1}^k:\bar w=1\}\subseteq U^k.
\]
Products of relations give sums, so $L$ is a subspace over the prime field. Conjugating relations shows that $L$ is stable under left multiplication by $P$, hence by $U$. Directly from the multiplication law,
\begin{equation}\label{eq:fox}
 K=\Phi(L),\qquad
 \Phi(T)=\sum_i T_iY_i,\qquad
 \sum_i T_i(g_i-I)=0\quad(T\in L).
\end{equation}
The last equality follows by telescoping $\bar w-I$.

The incidence equation on the right places an upper bound on the available derivatives. For the reverse bound we need to know the cost of all the other constraints. Give $U^*$ the action $(g\varphi)(T)=\varphi(Tg)$. For a left $P$-module $M$, denote by $Z^1(P,M)$ the space of maps $z$ with $z(gg')=z(g)+gz(g')$. Let $H^1(P,M)$ be its quotient by the maps $g\mapsto gv-v$, $v\in M$.

\begin{lemma}\label{dual}
There is a natural linear isomorphism
\[
 L^\perp\simeq Z^1(P,U^*).
\]
Consequently $\dim L\ge l\dim U-\dim H^1(P,U^*)$.
\end{lemma}
\begin{proof}
For a functional $\theta$ on $U^k$ annihilating $L$, set
\[
 z_\theta(\bar w)(T)=\theta\big((T\partial_i w)_i\big).
\]
If $\bar w=\bar v$, the difference of the derivatives comes from $wv^{-1}$, and left multiplication by $T$ preserves $L$. This proves well-definedness. The product rule gives the cocycle identity. In the opposite direction send $z$ to
\[
 (T_i)_i\longmapsto\sum_i z(g_i)(T_i).
\]
Indeed $\sum_i z(g_i)(T\partial_i w)=z(\bar w)(T)$, by induction on the word, so this functional annihilates $L$. The two maps are inverse by the same identity and evaluation on single letters. Coboundaries have dimension at most $\dim U$, which gives the inequality.
\end{proof}

\subsection*{Successive digit extensions}
The extra cost of a digit is particularly transparent when $p=2$. If $S$ swaps the children, $t=S-I$ satisfies $t^2=0$. A matrix acting on children has the action on parents as its constant term. The coefficient of $t$ records which edges carried a swap. After the constant term has vanished, the next incidence equation sees only the permutation of the parents. In particular it is an equation on half as many sites.

For general $p$, identify the child space with
$\Fp[t]/(t^p)$ by sending the digit $u$ to $(1+t)^u$ for $0\le u<p$. Thus a translation by one multiplies by $1+t$. The sum of the coefficients in the digit basis is reduction modulo $t$. We use the tensor product in order from the root, with a separate copy of $t$ at each step.

Let $\mathcal O_j$ be the orbits of $P$ on $X(j)$. With each $0\le j<h$, $O\in\mathcal O_j$ and $1\le a<p$ associate the space of matrices
\begin{equation}\label{eq:layers}
 M\otimes t^a\otimes I_{\rm tail},\qquad M\in\operatorname{Mat}_O(\Fp),
\end{equation}
extending $M$ by zero on the other vertices of depth $j$. Here $t^a$ denotes multiplication on digit $j+1$, and the tail consists of the last $h-j-1$ digits. Write $\mathcal A$ for the sum of all these spaces and the scalar matrices. It contains $U$. In fact a permutation matrix at depth $j+1$ has constant term its depth-$j$ matrix tensored with the identity on the child space, and all its remaining coefficients are supported within the depth-$j$ orbits. Iterate this expansion. Reduction on the last digit, then the preceding one, and so on, shows that the sum is direct. In particular
\begin{equation}\label{eq:ambient}
 \dim\mathcal A=1+(p-1)\sum_{j<h}\sum_{O\in\mathcal O_j}|O|^2 .
\end{equation}

Order the terms starting with the scalar, then by increasing $j$, within a level by orbit in any order, and within an orbit by increasing $a$. The grade of a subspace at a term means the projection to that term of the vectors with all preceding terms zero. Its dimension summed over terms gives the dimension of the subspace by successive applications of rank-nullity.

\begin{lemma}\label{cap}
At the term $(j,O,a)$ with $s=|O|$, the grade of $L$ lies in $s$ copies of the cycle space
\[
 \mathcal Z_O=\left\{(v_i)_i:\ v_i\in\Fp^{1\times O},\
 \sum_i v_i(g_{i,O}-I)=0\right\},\qquad \dim\mathcal Z_O=ls+1,
\]
where $g_{i,O}$ is the permutation on $O$. This remains true after projecting $L$ to the scalar and any selection of terms closed under taking earlier powers at the same orbit and all terms at its ancestor orbits. In particular
\begin{equation}\label{eq:capacity}
 \dim L\le k+(p-1)\sum_{j<h,O\in\mathcal O_j}s(ls+1)=l\dim\mathcal A+N .
\end{equation}
\end{lemma}
\begin{proof}
Reduce \eqref{eq:fox} to depth $j+1$ and restrict to the children of $O$. This is multiplication of matrices over $\Fp[t]/(t^p)$. The earlier powers at $O$ and the ancestral terms of each $T_i$ vanish. Other orbits at these depths have disjoint support on the restriction. The coefficient at $t^a$ therefore multiplies the constant term $g_{i,O}-I$. Reading one row gives the displayed equation. This local calculation works for the indicated projections even when some parent orbits split.

The image of the row incidence map is the hyperplane of sum zero. Its generators are edge differences, which span all differences by connectedness. Thus the kernel has dimension $ks-(s-1)$. Add the $k$ scalar entries and use $(p-1)\sum_{j<h}p^j=N-1$.
\end{proof}

\begin{proof}[Proof of \eqref{best}]
It suffices to consider $n\ge k$. Take $h=\lceil\log_p(n/l)\rceil$ and $R=p^h$. Since the orbit sizes at depth $j$ sum to $p^j$, their squares sum to at most $p^{2j}$. Equations \eqref{eq:abelcost}, \eqref{eq:ambient} and \eqref{eq:capacity} give
\[
 D_{n,k}\ge R(n-h)-l\left(1+\frac{R^2-1}{p+1}\right)-R
 =F_p(n,k)-R(h+1)+1 .
\]
Use $R\le pn/l$.
\end{proof}

\section{Cycles realized by relation derivatives}\label{sec:cohom}
The preceding bound would be of little use for a random tuple if many of the cycles could never occur as leading terms of relation derivatives. We bound that defect in terms of the \emph{top} index. In this section $\mathcal P(h,b)$ denotes a polynomial in $1+h,1+b$ with positive coefficients depending only on $p$. It can increase from line to line. In particular its degree stays independent of $k$. Put $r=|\mathcal O_h|$.

\begin{lemma}\label{algap}
We have $\dim\mathcal A-\dim U\le bN$.
\end{lemma}
\begin{proof}
Let $P_j$ be the depth-$j$ image of $P$, and let $C_j\le V_j$ be the kernel of $P_{j+1}\to P_j$ expressed in local shifts. Write $\beta_j$ for its codimension. The order formula gives $\sum_{j<h}\beta_j=b$. Choose $p^j-\beta_j$ vertices on which the shifts project fully, by choosing independent coordinate functionals on $C_j$.

In the kernel of the projection of the matrix span at $j+1$ to the span at $j$, consider $(c-I)g$, with $c\in C_j$ viewed as a permutation and $g\in P_{j+1}$. At a chosen output vertex prescribe a shift $u$ and prescribe zero at the other chosen vertices. In this row of child blocks the only possible nonzero entry is in the column transported to that vertex by $g$. It is
\[
 \big((1+t)^u-1\big)(1+t)^v
\]
for a fixed shift $v$ of $g$. Varying $u$ spans the ideal $(t)$, since $(1+t)^v$ is a unit. Varying $g$ reaches every column of the same orbit. Thus, on projecting to the chosen rows, we obtain all the expected coefficients. Each omitted row costs at most $(p-1)p^j$ dimensions. The projections of spans are onto, so we may sum the costs over all $j$.
\end{proof}

\begin{lemma}\label{coholemma}
For any orbit $O\in\mathcal O_j$, $j\le h$, and any $P$-invariant subspace $B\le\Fp^O$,
\[
 \dim H^1(P,\Fp^O/B)\le\mathcal P(h,b).
\]
Consequently $\dim H^1(P,U^*)\le Nr\mathcal P(h,b)$.
\end{lemma}
\begin{proof}
First, $\gen(P)$ and the generator numbers of the stabilizers $P_x$ of individual vertices are at most a common polynomial $D_0=\mathcal P(h,b)$. Their indices in $W_h$ are at most $p^{b+h}$, so Lemma~\ref{genbound} applies. For any module $M$ we have the crude bound $\dim H^1(P,M)\le D_0\dim M$ by specifying values on generators. We will also use subadditivity of the dimension of $H^1$ under an extension. In fact, if a cocycle maps to a coboundary in a quotient, lift the vector giving that coboundary and subtract its coboundary. The resulting cocycle takes values in the submodule.

For a full orbit module choose $x\in O$. The map $z\mapsto(g\mapsto z(g)_x)$ on $P_x$ sends cocycles to homomorphisms into $\Fp$ and vanishes on coboundaries. Its kernel consists of coboundaries. To see this, choose $u_y x=y$ for $y\in O$ and set $c_y=z(u_y)_y$. If the restriction vanishes, compare $gu_y$ and $u_{gy}$, which differ on the right by a stabilizer element. This gives $z(g)_{gy}=c_{gy}-c_y$, as required. Hence the full module costs at most $D_0$.

For a quotient, filtering by the last digit without using the local action could multiply the estimate by $p$ at every step. We show that at most one piece needs recursion. Let $Q$ be the parent orbit of $O$ for $j\ge1$. Each fiber of $O\to Q$ has size one or $p$, since the action at a vertex is cyclic of prime order. In the first case pass directly to $Q$. In the second case use
\[
 \Fp^O=\Fp^Q\otimes\Fp[t]/(t^p).
\]
Let $B_a\le\Fp^Q$ consist of the coefficients of $t^a$ of vectors in $B$ whose lower powers vanish. The successive quotients of the induced filtration on $\Fp^O/B$ are $\Fp^Q/B_a$, $0\le a<p$.

Suppose first that $|Q|>b$. If $B_a\ne0$ and $a<p-1$, then $B_{a+1}$ contains all pointwise products
\[
 (c|_Q)\,u,\qquad c\in C_{j-1},\quad u\in B_a .
\]
Indeed apply the corresponding shift minus the identity to a lift of $u$. The linear coefficient of $(1+t)^v-1$ is $v$. By transitivity, at every coordinate some $u\in B_a$ is nonzero. At least $|Q|-b$ coordinates of $c|_Q$ can be chosen independently. Projecting onto these coordinates, the products span all unit vectors. Thus $B_{a+1}$ has codimension at most $b$, and is again nonzero. Before the first nonzero $B_a$ we have full orbit modules, and after it the quotients have dimension at most $b$. Only the first nonzero piece can require another step. When $|Q|\le b$, use the crude bound on the entire quotient. Altogether the cost is at most $D_0(1+jp(1+b))$, including the root case.

Finally restriction of functionals from $\operatorname{End}(V_h)$ to $U$ is onto. Under the action in Lemma~\ref{dual}, the dual of the whole matrix space is a sum of $N$ copies of $V_h$. For example fix a row $x$ and send $v$ to the functional $T\mapsto(Tv)_x$. Add the $Nr$ orbit summands of these copies one at a time in the image. Each successive quotient is a quotient of a single orbit module. Subadditivity proves the result.
\end{proof}

Write $C_L=l\dim\mathcal A+N$ for the sum of the capacities in Lemma~\ref{cap}. The last two lemmas and Lemma~\ref{dual} give
\begin{equation}\label{eq:defect}
 0\le C_L-\dim L\le N\big(1+lb+r\mathcal P(h,b)\big).
\end{equation}

\subsection*{Evaluating the cycles}
For $j\le h$ let $Y_{i,j}$ be obtained by summing the rows of $Y_i$ above each depth-$j$ vertex. Define $q_O$ as the rank of the map
\[
 \mathcal Z_O\longrightarrow\Fp^{1\times d},\qquad
 (v_i)_i\longmapsto\sum_i v_i Y_{i,j}|_O .
\]
Let $q_*$ be the rank of the $k$ rows $Y_{i,0}$ stacked together.

\begin{proposition}\label{cycleimage}
With $s=|O|$, one has
\begin{align}
 \dim K &\ge q_*+(p-1)\sum_{j<h,O\in\mathcal O_j}s q_O-(C_L-\dim L),\label{eq:imlow}\\
 \dim K &\le k+(p-1)\sum_{j<h,O\in\mathcal O_j}s\min(d,ls+1).\label{eq:imhigh}
\end{align}
\end{proposition}
\begin{proof}
Decompose $V_h^d$ in the same order as the matrices. Its first component has dimension $d$. At $(j,O,a)$ the component is an $s$ by $d$ matrix. Explicitly, a vector through the first $j$ digits is tensored with $t^a$ at the next digit and the basis vector $1$ at each later digit. The decomposition is direct, by reducing the last digit modulo $t$ successively.

The map $\Phi$ respects the resulting filtrations. A term \eqref{eq:layers} first acts at $(j,O,a)$ by $M Y_{i,j}|_O$. To check this, sum over the digits after $j+1$ and read the coefficient of $t^a$. Multiplication by $t^a$ retains only the constant coefficient of the input in that grade. Further terms lie in higher powers or over descendants of $O$. On the full row cycle spaces the rank is therefore $s q_O$ and on the scalar term it is $q_*$. At each grade restricting to the actual leading derivatives costs at most their codimension there. Independent leading outputs lift to independent outputs. Adding the bounds proves \eqref{eq:imlow}.

For the upper bound the rank of a leading map alone could miss outputs that first appear later. Project $L$ to the scalar and the terms with $ls<d$. These terms contain all their ancestors, since orbit size cannot decrease down a path. By Lemma~\ref{cap} the dimension of this projection is at most $k$ plus the capacities at the selected terms. A vector killed by the projection has output supported only in the components with $ls\ge d$, since descendants of such an orbit have the same inequality. Each of these components has dimension $sd$. This proves \eqref{eq:imhigh}.
\end{proof}

\section{The almost sure index profile}\label{sec:profile}
We prove \eqref{near}. A horizontal cut now suffices, but its height must be chosen with some care. We first work with each deterministic integer $M\ge2$ and take
\begin{equation}\label{eq:hcut}
 2\le k\le n+1,\qquad h=M+\lceil\log_p(n/l)\rceil,\qquad N=p^h.
\end{equation}
We can omit finitely many $n$ for which some $h\ge n$. At the end we select $M$ on an event of probability one common to all these choices. This permits the slowest growing orbit to determine the cut without disclosing any labels below it in the probability estimates.

\subsection*{The top and its orbits}
For a Haar sequence, Theorem~\ref{main} gives almost surely a polynomial bound on the depth-$h$ index logarithm $b$, uniformly in $k$. The same conclusion holds with a prescribed full cycle $x$. Indeed the centralizer of its restriction in the symmetric group on $p^h$ letters consists of the powers of that cycle, all in $W_h$. Thus its $W_h$-conjugacy class has probability $p^{-h}$. The index law for a prescribed first element is constant on that class, by simultaneous conjugation. Apply \eqref{sharp} to the pair with parameter $c_0(h+t)$ and multiply the failure probability by $p^h$. For $c_0$ sufficiently large the sum over $h$ is at most $Ce^{-ct}$. The index only decreases on adding generators. The price $p^h$ is affordable at this stage because we need only a polynomial bound in the height of the top.

We also have almost surely, for each fixed $M$ and all sufficiently large $n$,
\begin{equation}\label{eq:largek}
 b=0\quad\text{whenever}\quad k\ge C_p\log(n+2)
\end{equation}
in \eqref{eq:hcut}. Indeed generation of $W_h$ is detected by its elementary abelian quotient of dimension $h$, by Lemma~\ref{basic} and the fact that maximal subgroups of finite $p$-groups are normal of index $p$. Testing the last $l$ columns against nonzero linear forms costs at most $p^{h-l}$. Sum over $n,k$ using $p^h\le p^{M+1}n$.

With a prescribed cycle every level is transitive. For Haar sampling let $A_k$ be as in the theorem. It exists almost surely and is at most $A_2<\infty$ by Lemma~\ref{orbits}. Its exact distribution is given by the following branching rule. Starting from one orbit of size one, an orbit of size $s$ produces
\begin{equation}\label{eq:branch}
 \begin{cases}
 p\text{ orbits of size }s &\text{with probability }p^{-1-ls},\\
 1\text{ orbit of size }ps &\text{otherwise}.
 \end{cases}
\end{equation}
The choices are independent between orbits conditional on the previous levels. This follows from the $1+ls$ independent return labels in $C_p$ at that orbit. Hence
\begin{equation}\label{eq:products}
 \Prob(A_k=1)=\prod_{j\ge0}(1-p^{-1-lp^j}),\qquad
 \E A_k=\prod_{j\ge0}\frac{1-p^{-1-lp^j}}{1-p^{-lp^j}}.
\end{equation}
For the mean, follow a single orbit of size $s$ until its descendants first reach size $ps$. With $q=p^{-1-ls}$, the expected number first reaching $ps$ after $u$ successive splits is $(pq)^u(1-q)$. Sum over $u\ge0$ and iterate. The numbers at these first crossings increase to $A_k$, since almost surely only finitely many splits occur. This gives the second product by monotone convergence.

The sum over $k$ of $1-\Prob(A_k=1)$ is finite by the first product. Thus only finitely many $k$ have any split. For each such $k$, after a finite initial segment there are $A_k$ chains of orbits, each of size $p^{j-c}$ at depth $j$ for an integer $c\ge0$ fixed along that chain. All these offsets and initial segment lengths are bounded by a single almost surely finite random constant. This includes all other $k$ by taking offset zero.

\subsection*{The ranks conditional on the top}
Fix $M,n,k$ as in \eqref{eq:hcut} and expose the depth-$h$ actions. Each fresh $Y_i$ has independent uniform entries, and so does its pushdown $Y_{i,j}$, since the sums have disjoint nonempty supports. For a fixed orbit $O$ we can select $ls$ vectors from the image defining $q_O$ that are independent uniform samples in $\Fp^d$. With all $k$ columns fresh, evaluate $ls$ independent vectors of the cycle space against the random labels. With the first column prescribed, use each fresh edge in turn and close it along the first cycle. Each resulting vector has a different fresh label plus a prescribed offset. In either experiment we also have $l$ fresh samples at the scalar term.

For $m$ independent uniform rows of length $d$, a rank below $\min(m,d)-q$ has probability at most $p^{-q}$ for any positive integer $q$. Indeed use the first $\min(m,d)-q$ rows when this number is positive and sum the probabilities of dependence on their predecessors. With $q=\lceil C_p\log(n+2)\rceil$ a union bound over $k$ and all the orbits through the cut is summable in $n$, since $N\le p^{M+1}n$. No independence across the tests is required. Almost surely, for all sufficiently large $n$,
\[
 q_O\ge\min(ls,d)-q,\qquad q_*\ge\min(k,d)-q-1
\]
at every indicated cut.

\subsection*{Equality in the abelian cost}
Let a block consist of the $p^2$ grandchildren of a vertex at depth $h-2$. We claim that almost surely, for all sufficiently large $n$ and all the indicated $k$, equality holds in \eqref{eq:abelcost} whenever the following top conditions hold. For every orbit of block roots of size $a$ require
\begin{equation}\label{eq:goodtop}
 la\ge (p^2+4)n,\quad a>p(1+b\log p)^2,\quad
 \gen(P_{(B)})\le n ,
\end{equation}
where $P_{(B)}$ fixes a block $B$ of that orbit pointwise. The logarithm in the middle condition is to base two.

To see the claim, condition just on the top. Use the return words of Section~\ref{sec:orbits} on the orbit of $B$. When the first column is prescribed, use all but one of the first-cycle edges as a spanning tree. In both cases we have at least $la$ independent uniform section vectors with prescribed permutations. Discarding at most $(p^2)!$ references gives independent uniform samples in $W_d^{p^2}$ on words fixing $B$ pointwise, with their top values already specified.

If the projection of the top kernel onto this product is proper, a nonzero homomorphism to $\Fp$ vanishes on that projection. Composing on the free group stabilizer of $B$ pointwise then gives a homomorphism factoring through $P_{(B)}$. For each choice of the two homomorphisms every sample must take a prescribed value. By \eqref{eq:goodtop} the conditional cost is at most
\[
 p^{\,p^2d+n-la+(p^2)!}.
\]
This is summable even after counting all $k$ and blocks. Thus eventually every projection is full whenever \eqref{eq:goodtop} holds.

The subgroup $K$ of the abelian product is $P$-invariant. The group acting independently inside the two extra levels has intersection with $P$ of index at most $p^b$. Lemma~\ref{differences} now gives all sibling differences. These imply full projections on the abelianizations of two vertices in different blocks. For two vertices in one block we already have full projection. Since the groups are finite $p$-groups, full abelian projection gives full projection on the corresponding pair of groups. Proposition~\ref{isolation} gives $(W_d')^N$ in the top kernel, proving the claim.

\subsection*{Choosing the cut and summing}
Intersect the probability-one events for all fixed $M$. Take $M$ large enough that the orbit descriptions above give $la\ge(p^2+4)n$ for every block orbit at all sufficiently large $n$. This is possible since $a=p^{h-2-c}$ on a chain, and $h$ tends to infinity for each of the finitely many exceptional $k$. For the other $k$ the offset is zero. Enlarge $M$ also to have $p^{M-2}>p$. The pointwise stabilizer of a block has index at most $p^{b+p^2h}$ in $W_h$, so Lemma~\ref{genbound} bounds its generator number by a polynomial in $\log(n+2)$ with a random constant. For $k<C_p\log(n+2)$ the minimum $a$ grows at least as fast as a constant times $n/\log(n+2)$, which gives the middle condition in \eqref{eq:goodtop}. For larger $k$ use \eqref{eq:largek} and transitivity.

In \eqref{eq:defect} the term $lb$ is now bounded by a polynomial in $\log(n+2)$ by \eqref{eq:largek}. Apply Proposition~\ref{cycleimage} and equality in \eqref{eq:abelcost}. Using $k\le d+h+1$ and $(p-1)\sum_{j<h,O\in\mathcal O_j}|O|=N-1$, we obtain
\begin{equation}\label{eq:sumprofile}
 D_{n,k}=(n-k)_++(p-1)\sum_{j<h,O\in\mathcal O_j}|O|(n-l|O|)_+
  +O_\omega\big(N(\log(n+2))^B\big).
\end{equation}
In detail, each repeated row test loses at most $q+1$ in replacing its rank by $\min(d,ls)$, apart from the total defect \eqref{eq:defect}. The scalar error is at most $q+h+2$. Replacing $d$ by $n$ in the positive parts then costs at most $Nh$.

For $A_k=1$ the sum already has every nonzero term of \eqref{cost}. For each exceptional $k$, finish the sum separately on its $A_k$ chains by shifting $j$ to $j-c$. Each chain reaches the cutoff $l|O|\ge n$ by depth $h-2$. Changing the bounded initial segments and counting the scalar term once per chain costs $O_\omega(n)$. Only finitely many $k$ are involved, so this is $O_\omega(N)$ there. Since $N\le p^{M+1}n/l$, this proves \eqref{near} up to $k=n+1$. For larger $k$ the function $F_p(n,k)$ vanishes, and the loss is bounded by its value at $k=n+1$. This completes the proof of Theorem~\ref{profile}.

For Haar sampling and fixed $k$ we also obtain $D_{n,k}/F_p(n,k)\to A_k$ in every finite positive moment. Indeed \eqref{sharp} provides a common random majorant with all finite moments for the ratio at sufficiently large $n$. Together with \eqref{eq:products} this gives the leading term of the expected index logarithm.

\section{The exact minimum}\label{sec:minimum}

Where two slopes of \eqref{cost} meet, even the constant terms in the count of relations matter. Consider the binary tree and take $n=4k-1$. Counting all relations through the second level gives the lower bound $4n-6k-2$. Counting them through the third gives $8n-22k+3$. For all sufficiently large $k$ the exact minimum is $4n-6k+1$, two units above the larger of these bounds. The obstruction comes from the first-order changes on the third level, summed separately below the two children of the root. We develop a formula that includes these intermediate tests.

Write $D^{\min}_{n,k}$ for the least value of $D_{n,k}$ over all tuples. For $h\ge1$ set
\begin{align}
 u_h&=1+\frac{p^{2h}-1}{p+1},&
 \tau_h&=\binom p2\sum_{j=0}^{h-2}p^j(h-1-j)^2,\label{eq:tau}\\
 B_h&=p^h(n-h)-l u_h-1+\tau_h,& B_0&=0.\label{eq:Bh}
\end{align}
Here and below $l=k-1$. Use the following list of positive integers in decreasing order, with repetitions. Put $r=h-1$, $s=p^r$. For each $0\le j<r$ include
\begin{itemize}
\item $(p-1)(r-1-j)$ copies of $p^{j+1}$,
\item one copy of $p^j$ if $p=2$, and $(p-1)/2$ copies of $p^{j+1}$ if $p$ is odd.
\end{itemize}
Denote the list by $w_1,\ldots,w_L$, empty for $h=1$. Its sum is $\tau_h-\tau_{h-1}$, with $\tau_0=0$. Define
\begin{equation}\label{eq:corner}
 d=n-h,\qquad
 \epsilon=\mathbf1_{\{p=2,\ h>1\}},\qquad m=ls+\epsilon,\qquad q=m-d.
\end{equation}

\begin{theorem}\label{exactmin}
Let $h\ge1$ and suppose
\begin{equation}\label{eq:band}
 k\ge C_p(1+h)^3,\qquad
 \frac{p+2}{3p}ls\le d\le \frac{2p+1}{3p}lps .
\end{equation}
Then
\begin{equation}\label{eq:min}
 D^{\min}_{n,k}=
 \begin{cases}
 B_h & q<0,\\
 B_{h-1}+\displaystyle\sum_{i>q}w_i & q\ge0 .
 \end{cases}
\end{equation}
Under either sampling law of Theorem~\ref{profile}, the minimum is attained with probability at least $c_p>0$. The probability of missing it is at most
\[
 C_p\left(p^{-c_p k}+p^{-\operatorname{dist}(q,[0,L])}\right).
\]
\end{theorem}

Here the subscripts on constants indicate dependence on $p$. For $2\le k\le n$ with $k\ge C'_p(1+\log n)^3$ a cut satisfying \eqref{eq:band} always exists. Take the first $h\ge1$ satisfying the upper inequality. If $h>1$, the preceding failure gives $d+1>(2p+1)ls/(3p)$, which implies the lower inequality for large enough $k$. For $h=1$ use $d\ge l$. When $k\ge n$, the minimum is zero by generation modulo the level sums.

In the opening example $h=3$, $s=4$, $q=1$ and the list is $(2,2,1)$. Thus the additional cost over $B_2$ is $2+1$. At the other extreme, for fixed $h$ and $k/n$ in a compact subinterval of $(p^{-h},p^{1-h})$, the answer is $B_h$ for all large $n$. Use height $h$ or $h+1$ in the theorem. In both cases the failure probability decays exponentially in $n$, so almost surely the minimum is attained eventually throughout the subinterval. At $k/n=p^{1-h}$ the integer offset matters. Section~\ref{sec:corners} gives the limiting distribution there.

\subsection*{Functions whose differences are matrix coefficients}
We first compute the dimension of the relation space for the full top. We use the following description also for quotients $R$ of the algebra $U=\operatorname{span}_{\Fp} W_h$ in its permutation representation. In this section $U$ always refers to the full top. View $R^*$ as functions on $W_h$ by evaluation on the images of group elements. The quotients used below preserve the augmentation, so constants belong to $R^*$.

For $f:W_h\to\Fp$ put $\Delta_x f(g)=f(gx)-f(g)$. If $\Delta_x f\in R^*$ for all $x$, then $x\mapsto\Delta_x f$ is a cocycle in $R^*$. Conversely every such cocycle $z$ arises in this way by taking $f(g)=z(g)(I)$. Only constants map to zero. We may use the same correspondence on a subgroup, with its own matrix span. By Lemma~\ref{dual}, if a space of these functions restricts to dimension $v$ on $P$ and contains the constants, the dimension of the projected relation space satisfies
\begin{equation}\label{eq:potential}
 \dim L_R(P)\le k\dim\operatorname{span}_R P-v+1 .
\end{equation}
Indeed differences descend to the matrix span of the subgroup, and projecting relation derivatives gives exactly the derivatives in the projected algebra.

Write $\sigma_y(g)$ for the local shift of $g$ at the \emph{target} vertex $y$. If $A$ is a vertex and $|A|\le b<h$, let $S_{A,b}(g)$ be the sum of shifts at depth $b$ below $A$, including $A$ itself when $b=|A|$. Thus
\[
 S_{A,b}(gx)=S_{A,b}(g)+S_{g^{-1}A,b}(x).
\]
We use the products
\begin{equation}\label{eq:forks}
 S_{A,b}\, S_{B,c},\qquad A,B\text{ distinct children of the same vertex},\qquad
 |A|\le b,c<h ,
\end{equation}
counting each choice once up to exchange of the two factors. There are $\tau_h$ such functions.

\begin{lemma}\label{fullfunctions}
The functions whose right differences lie in $U^*$ form the direct sum of $U^*$ and the span of the independent products \eqref{eq:forks}. In particular, if $P=W_h$, then
\begin{equation}\label{eq:fullL}
 \dim L=l u_h+1-\tau_h .
\end{equation}
\end{lemma}
\begin{proof}
A matrix coefficient records where a specified vertex is sent, including those above the last level by projection. Knowing $g^{-1}A$ determines $g^{-1}B$, since their digit difference is preserved. In a right difference of \eqref{eq:forks}, the term containing $S_{A,b}(g)$ is multiplied by a function of $g^{-1}B$. For each summand at $y$ below $A$, the preimage of a specified child of $y$ determines both $\sigma_y(g)$ and $g^{-1}B$. Thus each weighted summand is a matrix coefficient. The term with $A,B$ exchanged and the remaining term are covered by the same observation. A mixed difference at a pair of incomparable vertices, turning each shift from zero to one and leaving all other shifts zero, vanishes on $U^*$ and picks out exactly the coefficient of the corresponding product. This proves independence.

For completeness we show that these are all the functions. Put $X=X(r)$, $Q=W_r$ and write $g=(v,a)$ for its last shifts $v\in\Fp^X$ and its action $a\in Q$, so $(v,a)(w,b)=(v+aw,ab)$. By using the preimage of each child, the elements of $U^*$ are precisely
\begin{equation}\label{eq:matrixfunctions}
 b_0(a)+\sum_{y\in X} b_{y,a^{-1}y}(v_y),\qquad
 b_{y,z}(0)=0,
\end{equation}
where $b_0$ is a matrix coefficient in the span at height $r$, and all the one-variable functions subject to the displayed normalization are allowed. In particular the dimension is $u_h$, also by Lemma~\ref{algap}.

Let $f$ have all right differences in $U^*$. Right multiplication by a shift at $x$ increments $v_{ax}$. At fixed $a$, the first differences are therefore sums of one-variable functions. For $y\ne z$, the mixed difference in $v_y,v_z$ depends only on $v_y$ by taking the $z$ difference first, and only on $v_z$ in the other order. Hence it is constant in $v$. Right differences by $(0,b)$ imply that this constant is independent of $a$ as well. Write it as $c_{yz}$. For any fixed $x$ with $ax\ne z$, the coefficient $c_{ax,z}$ in the difference by the shift at $x$ depends only on $a^{-1}z$, by \eqref{eq:matrixfunctions}. Thus $c_{yz}$ is constant as $y$ runs over an orbit of $Q_z$. Each such orbit away from $z$ consists of all leaves below a sibling of an ancestor of $z$ (possibly a sibling of $z$ itself). Symmetry in $y,z$ shows that the mixed differences can be removed by subtracting the products with both levels equal to $r$.

With all mixed differences zero the function is a sum of one-variable terms at fixed $a$, up to a constant in $v$. For $ax=y$, the first difference in $v_y$, less its value at zero, depends only on $y,x$ and $v_y$. The corresponding one-variable terms for any two such $a$ differ by an affine function, since a function on $\Fp$ with constant first difference is affine. Subtract representatives in \eqref{eq:matrixfunctions}. We are left with
\[
 b(a)+\sum_y v_y f_y(a).
\]
For fixed $b'\in Q$, the difference $f_y(ab')-f_y(a)$ depends only on $a^{-1}y$. Consequently
\[
 f_y(ua)-f_y(a)=f_y(u)-f_y(1)\qquad(u\in Q_y).
\]
The right side is a homomorphism on $Q_y$. This stabilizer is the direct product of the groups on the sibling subtrees off the path to $y$, since a local shift fixing a child is trivial. By Lemma~\ref{basic}, its characters are spanned by the $S_{B,c}$ on these subtrees, $c<r$. These sums extend to functions on $Q$ satisfying the same identity for left multiplication by $Q_y$. Subtraction leaves a function of $a^{-1}y$, removable in \eqref{eq:matrixfunctions}. We may therefore write
\[
 f_y(a)=\sum_{B,c}\lambda_{y,B,c} S_{B,c}(a).
\]

For any $x$, the function $a\mapsto f_{ax}(a)$ is a matrix coefficient at height $r$, by setting $v=0$ in the right difference by the shift at $x$. Fix siblings $A,B$, take $x$ below $A$, and let $a$ supported in $A$ send $x$ to any $y$ below $A$. Change a single shift at depth $c$ in $B$ from zero to one. The change in $f_{ax}(a)$ is $\lambda_{y,B,c}$. The change in any matrix coefficient is independent of the action inside $A$, since the altered entries are in $B$. Hence $\lambda_{y,B,c}$ is constant below $A$. These remaining terms give precisely the products with just one level equal to $r$. The term $b(a)$ is handled by induction, starting with constants at height zero. The cocycle correspondence and Lemma~\ref{dual} give \eqref{eq:fullL}.
\end{proof}

\subsection*{Observing only some of the last digit}
Take $h\ge2$. In a last-digit matrix over $\Fp[t]/(t^p)$ keep the constant term, and in the coefficient of $t$ sum the rows below each vertex of depth $i$, where $0\le i\le r$. Put $a=p^i$. Denote the resulting algebra by $R_a$. Indeed the kernel is a two-sided ideal: in a product with an element of the kernel, the linear coefficient is multiplied on one side by a constant term. Such matrices act on the sums over prefixes, and multiplication on the right commutes with summing rows. Thus
\[
 \dim R_a=u_r+as .
\]
Here the last matrix coefficient before summing may be arbitrary by Lemma~\ref{algap}. We use the same projection on each column of $V_h^d$. The action descends to this projected space of dimension $(s+a)d$, by the product rule in the last digit. Consequently
\begin{equation}\label{eq:partialcut}
 D_{n,k}\ge(s+a)d-\dim L_{R_a}(P).
\end{equation}
Throughout this calculation $P$ may be any subgroup generated by the top tuple.

Identify $V_j$, $0\le j\le r$, with the functions on $X$ constant on each depth-$j$ subtree. Write $[y]_i$ for the length-$i$ prefix. If $y\in X$, $j<r$ and $c\in\Fp^\times$, denote by $B_{j,c}(y)$ the sibling of $[y]_{j+1}$ obtained by adding $c$ to the last digit of that prefix. Thus
\[
 g^{-1}B_{j,c}(y)=B_{j,c}(g^{-1}y).
\]
The following description explains the integers in the list $w_1,\ldots,w_L$. Group the products involving the last level into families.
\begin{itemize}
\item For $j+1\le b<r$ and $c\ne0$, one family consists of
\begin{equation}\label{eq:weighted}
 \sum_{y\in X} f(y)\,\sigma_y(g)\, S_{B_{j,c}(y),b}(g),\qquad f\in V_{j+1}.
\end{equation}
Its dimension is $p^{j+1}$.
\item If $p$ is odd, take also $b=r$ and one $c$ from each pair $\{c,-c\}$. The orientation lists each unordered pair of siblings exactly once.
\item If $p=2$ and $b=r$, use the product of the two child sums at level $r$ for each parent at depth $j$, with arbitrary weights on the parents. The dimension is $2^j$. In this case we count each product directly, to avoid doubling it in characteristic two.
\end{itemize}
Each family has a coefficient function $f$ in a space $V_\nu$ of dimension $w=p^\nu$. For the quotient $R_a$, restrict it to $V_{\min(\nu,i)}$. We retain dimension $\min(w,a)$.

Let $\mathcal F_a$ be the span of $R_a^*$, all individual last shifts, the products from height $r$, and the restricted families just described. For odd $p$ adjoin also
\[
 S_{A,r}^2,\qquad A\in X(i).
\]
Then all right differences of functions in $\mathcal F_a$ belong to $R_a^*$. To see this, write $g=(v,u)$. The terms of $R_a^*$ involving $v$ are exactly
\begin{equation}\label{eq:theta}
 \sum_{y\in X} v_y\,\theta_{[y]_i,u^{-1}y}
\end{equation}
for arbitrary arrays $\theta$. This follows from the coefficient of $t$ in $(1+t)^{v_y}$. For \eqref{eq:weighted} the coefficient of $v_y$ in the right difference by $x$ is $f(y) S_{B_{j,c}(u^{-1}y),b}(x)$. When $b=r$ there is also the contribution from the other orientation. Its weight is obtained by permuting siblings in $V_{j+1}$, which preserves $V_{\min(i,j+1)}$. In the binary case the coefficient is the parent weight times the sum in the opposite child of the preimage parent. The squares have the same property, since the coefficient there involves $S_{u^{-1}A,r}(x)$. The parts independent of $v$ are matrix coefficients on $W_r$ by the calculation for \eqref{eq:forks}. Individual shifts have differences on $W_r$ as well.

The individual last shifts add $s-a$ dimensions to $R_a^*$, by \eqref{eq:theta} and transitivity. The squares add $a$ for odd $p$, as is seen by varying a single shift. The mixed differences used in Lemma~\ref{fullfunctions} then count all the products. Thus
\begin{equation}\label{eq:dimfa}
 \dim\mathcal F_a=\dim R_a+\tau_r+s-\epsilon a+\sum_\nu\min(w_\nu,a).
\end{equation}

\subsection*{Lower bound for smaller top groups}
Replacing the full top by $P$ can remove constraints on relations. We show that each matrix dimension lost removes only polynomially many constraints. The estimate is uniform in the number of leaves.

\begin{lemma}\label{restrict}
Take $R=U$ with $\mathcal F$ the space in Lemma~\ref{fullfunctions}, or $R=R_a$ with $\mathcal F=\mathcal F_a$. Put $\eta=\dim R-\dim\operatorname{span}_R P$. Then
\[
 \dim\{f\in\mathcal F:f|_P=0\}\le C_p(1+h)^3\eta .
\]
\end{lemma}
\begin{proof}
Write $E$ for the space on the left. The space of functions in $R^*$ vanishing on $P$ has dimension $\eta$. The same holds for $(R^*)^\vee=\{g\mapsto b(g^{-1}): b\in R^*\}$, since $P$ is closed under inversion. For the full algebra these two spaces of coefficients agree. For $R_a$ both contain the coefficients at height $r$. Moreover $(R_a^*)^\vee$ contains every last shift $v_y$, by inversion in \eqref{eq:theta}.

For a vertex $y$ let $e_y$ denote the group element having shift one there and zero elsewhere. For $f\in E$ use the matrix with entries
\begin{equation}\label{eq:probe}
 F(y,x)= f(e_y x)-f(e_y)-f(x)+f(1),\qquad x\in W_h .
\end{equation}
We take the rows at a specified depth $b$. The columns indexed by $P$ span a space of dimension at most $\eta$, since $\Delta_x f\in R^*$ vanishes on $P$ for $x\in P$. Whenever each row as a function of $x$ belongs to $(R^*)^\vee$, the whole matrix has rank at most $2\eta$. Indeed restriction of the row space to $P$ loses at most $\eta$ dimensions.

First consider the full algebra. Start with the largest depth $b=r$ and proceed downwards, at each step passing to the subspace for which earlier product coefficients have vanished. The matrix-coefficient part of $f$ contributes rows in $U^*$ by left translation. For a product with maximum depth $b$, changing the shift at $y$ of depth $b$ adds one to the relevant factor if it contains $y$ and leaves the other factor unchanged. This gives a row in $U^*$ as well. Shallower products contribute zero.

Fix the other depth $c\le b$. At each depth $j< c$ fix two distinct child digits $\alpha,\beta$. For every vertex $z$ at depth $j$, take one row $y_z$ of depth $b$ below $z\alpha$ and one column $e_{v_z}$ with $v_z$ of depth $c$ below $z\beta$. On the diagonal we read exactly the coefficients of $S_{z\alpha,b}S_{z\beta,c}$. An off-diagonal entry uses a pair whose common ancestor is shallower. Process $j$ in increasing order for these two depths, requiring the previously read coefficients to vanish. The submatrix is now diagonal. A linear space of diagonal matrices of rank at most $2\eta$ has dimension at most $2\eta$: choose independent coordinate functionals on the space and prescribe one at all of them at once. Thus each choice of $b,c,j,\alpha,\beta$ costs at most $2\eta$ dimensions. Once all products are gone we lose at most another $\eta$ in $U^*$.

For $R_a$ begin with $b=r$. The rows in \eqref{eq:probe} belong to $(R_a^*)^\vee$. In fact \eqref{eq:theta} contributes only a function of the permutation at height $r$, given by a single preimage. Products and squares contribute sums of target shifts. The same diagonal test applies to the restricted products. For odd $p$ first test pairs with common ancestor at depth $j<i$, on which the squares give zero. Next choose one vertex $y$ below each prefix of length $i$ and use the same vertices for the columns $e_y$. Off-diagonal entries have already vanished. The diagonal entries are twice the square coefficients. Remove these and test the remaining pairs as before. Restricting the weights of a family only reduces the dimension counted by these tests.

There is one further issue before we can descend to shallower rows. The terms in \eqref{eq:theta} need not lie in $(R_a^*)^\vee$. For $x\in P$ write $u_x$ for its projection to $W_r$. After eliminating the last-level products and squares, the array in the last-shift part of $\Delta_x f$ is
\[
 \left(\theta_{A,u_x^{-1}z}-\theta_{A,z}\right)_{A\in X(i),\,z\in X}.
\]
All these arrays lie in the image of the $\eta$-dimensional space of coefficients vanishing on $P$. If the projection is transitive on $X$, at most $r$ elements of $P$ suffice to generate a transitive action there. Starting at the root, once transitivity has been reached at a level, adjoin an element fixing one vertex there and cycling its children. Such an element exists by transitivity at the next level. The arrays for these elements determine $\theta$ up to constants along each row, so we lose at most $r\eta$ dimensions by requiring $\theta$ to have constant rows. These terms can be absorbed into the individual shifts.

If the projection is intransitive, then $\eta\ge c_p s^2$. Indeed, if it is already intransitive at depth $r-1$, the last sum of orbit squares at height $r$ in \eqref{eq:ambient} loses at least $(1-1/p)p^{2(r-1)}$, since all orbit sizes are powers of $p$. If it is transitive at depth $r-1$, each orbit at depth $r$ projects bijectively to the preceding level. The representation is a sum of copies of the same permutation representation there and its matrix span has dimension at most $u_{r-1}$, with $u_0=1$. In either case passage to constant rows costs at most $as\le C_p\eta$.

Only height-$r$ functions and a linear combination of individual last shifts remain. For the rows at smaller depths the latter contribute linear combinations of target shifts, since $e_y$ permutes the last vertices. They contribute zero on the columns used for the shallower diagonal tests. We may therefore continue exactly as for the full algebra, finishing in $(R_a^*)^\vee$. Summing over at most $C_p(1+h)^3$ choices proves the lemma.
\end{proof}

Now \eqref{eq:potential} gives $\dim L_R(P)\le k\dim R-\dim\mathcal F+1$ under \eqref{eq:band}, since $k\eta$ pays for the restriction loss. For $U$ we deduce $D_{n,k}\ge B_h$. For $h\ge2$ we also have $D_{n,k}\ge B_r$ by applying the same argument at height $r$ (only the lower bound on $k$ is used). From \eqref{eq:partialcut} and \eqref{eq:dimfa} we get
\begin{equation}\label{eq:envelope}
 D_{n,k}\ge B_r+\sum_\nu\min(w_\nu,a)-a q .
\end{equation}
For $q\ge0$ the maximum of the additional term over $a=0,1,p,\ldots,s$ is exactly $\sum_{\nu>q} w_\nu$. The upper bound follows by splitting off the first $q$ entries, and equality follows by taking $a=w_{q+1}$ if $q<L$, or $a=0$ otherwise. The choice zero here stands for the bound at height $r$. For $h=1$, $q\ge0$ means $k\ge n$. This completes the lower bound in Theorem~\ref{exactmin}.

\section{Attaining the minimum}\label{sec:attain}
We keep \eqref{eq:band}. There are two points to check before optimizing ranks. The abelianized sections must see the entire loss, and the prescribed first generator must give the same rank calculation as a random one.

\subsection*{Normalizing the top}
Failure to generate $W_h$ has probability at most $p^{h-l}$ under either law. Conditional on a generating top tuple, with all columns fresh we may change the tuple to any other generating top tuple, retaining independent uniform lifts. With the first column prescribed we may do the same while keeping that column unchanged.

Here are details of this elementary change of words. The level sums give the Frattini quotient $W_h/\Phi_{\rm Fr}(W_h)=\Fp^h$, where the Frattini subgroup is the intersection of the maximal subgroups. Two surjections $\Fp^k\to\Fp^h$ differ by a change of basis. It can fix the first basis vector if the two first images agree and are nonzero, by first lifting a basis that starts with that image. Choose words with this matrix of exponent sums modulo $p$. Correct their values in $W_h$ by commutator words, which suffice by Lemma~\ref{basic}. In the prescribed case the first word can be the first letter itself. Such word substitution is a bijection on tuples in any finite $p$-group $G$. Indeed consider the finite $p$-group of functions $G^k\to G$ generated pointwise by the coordinate functions. The new words generate it modulo its Frattini subgroup, hence generate it. Thus we can recover the original letters by words. This proves bijectivity and preservation of the generated subgroup. Applying it at heights $n$ and $h$ proves the assertions about conditional laws.

\begin{lemma}\label{sharpderived}
With probability at least $1-C_p p^{-c_p k}$ we have $P=W_h$ and $D_{n,k}=Nd-\dim K$, where $N=ps$.
\end{lemma}
\begin{proof}
Choose the top so that the first $h$ letters generate it and the other $k-h$ are trivial there. This is possible also with the first cycle fixed. Write $G=W_d$ and let $H\le G^N$ be the top kernel. The space $K$ contains all top translates of the $k-h$ independent uniform matrices from the last letters.

Call the first coordinate in each copy of $G^{\rm ab}$ its root. We claim that $K$ projects onto all $N$ roots together with the remaining $d-1$ coordinates at any one site. Fix a small $\gamma>0$ with $1-2\gamma>(2p+1)/(3p)$. Among the first $\lfloor\gamma k\rfloor$ of the $k-h$ matrices with trivial top take one whose root column has nonzero sum. Failure costs $p^{-\lfloor\gamma k\rfloor}$. Its translates span the whole root space: a single $N$-cycle acts on this space as multiplication by $1+z$ in $\Fp[z]/(z^N)$, and the column is a unit by its nonzero sum. Subtract combinations of these translates from the remaining matrices to kill their roots. Conditional on the initial matrices and all roots, the deeper entries of the adjusted matrices remain independent uniform. They give at least $(1-2\gamma)kN$ independent rows of length $d-1$. Failure to span costs at most
\[
 p^{d-1-(1-2\gamma)kN}.
\]
Transitivity brings every row to any desired site without changing the zero roots. This proves the claim with the stated probability by \eqref{eq:band}.

In particular $H$ projects onto each $G$ by the Frattini criterion. Put $V=(G')^N$. We have $[V,H]=[G',G]^N$ by the individual projections. In $G/[G',G]$ the subgroup fixing the root digit is abelian. Elements supported at distinct children commute, and for two elements supported at one child we may conjugate one to a different child without affecting their commutator in this class-two quotient. Thus $G'/[G',G]$ is generated by commutators of the root shift with elements fixing the root digit.

Fix a site. Take in $H$ an element whose root vector is its unit vector and another with all roots zero and any prescribed deeper abelianization at this site. Their commutator realizes the indicated commutator there and is trivial at every other site modulo $[G',G]$. Hence $V\le H[V,H]$. If $H<VH$, a maximal subgroup of the finite $p$-group $VH$ containing $H$ would contain $[V,H]$ and thus $V$, a contradiction. We have proved $V\le H$, giving equality in \eqref{eq:abelcost}.
\end{proof}

For the rank of $K$ the two laws agree up to an error at most $p^{-d}$ in total variation conditional on full top. Normalize both to the same top tuple starting with the prescribed cycle. Conjugation by a base element adds $(I-g_i)C$ to $Y_i$ with a common arbitrary matrix $C$. Since $g_1$ is a single cycle, its difference from the identity has image the sum-zero space. We can concentrate $Y_1$ in one specified row, whose value is its total row sum. This leaves $K$ unchanged. Conditional on $Y_1$, all the other matrices are still independent uniform. The remaining row is nonzero for the prescribed full cycle: at every level the sum of its shifts is nonzero, by following a return around the preceding level. In the random case the row vanishes with probability $p^{-d}$. Any nonzero value can be sent to any other by a simultaneous invertible change of the $d$ columns. This preserves the rank and the law of the other matrices. We may therefore compute the rank under the all-random law. Lemma~\ref{sharpderived} was proved separately, since such a change of columns need not preserve the root coordinates.

\subsection*{The last part of the relation space}
For $h>1$ let $J$ be the kernel of reduction to height $r$ in $U$. It consists of all $s$ by $s$ matrices divisible by $t$ in the last digit. In $J$ and its output divide by $t$, working over
\[
 S=\Fp[t]/(t^e),\qquad e=p-1 .
\]
For $h=1$ take $J=U$ and $e=p$, without dividing by $t$. Then $s=1$. In both cases $\epsilon=\mathbf1_{\{e=1\}}$.

Except on an event of probability at most $C_p p^{-c_p n}$, every vector in the kernel of $\Phi|_L$ belongs to $J^k$. For $h=1$ this is automatic. Otherwise apply the leading-map argument of Proposition~\ref{cycleimage} to the scalar and all levels $j<r$. In each cycle space a basis evaluates to independent uniform rows, as all columns are fresh. There are at most $ls/p+1$ rows in each test, including the scalar one. By \eqref{eq:band} this is below $d$ by a positive multiple of $n$ for sufficiently large $k$. A union bound proves the assertion.

We describe the constraints on $L\cap J^k$ and the resulting random map. Put $b_*=1-\epsilon$. In suitable coordinates the domain consists of
\begin{equation}\label{eq:lastdomain}
 T\in\operatorname{Mat}_{s\times m}(S),\qquad
 w\in\Fp^s\quad\text{if }b_*=1,\qquad T\bmod t\in\mathcal E .
\end{equation}
Here $\mathcal E$ is a subspace of $\operatorname{Mat}_{s\times m}(\Fp)$. Specify its annihilator using the entrywise pairing. For each family of weight $w_\nu$ reserve a separate column of $T$, or two separate columns for a family with $b=r$ and odd $p$ in \eqref{eq:weighted}. In one column put the functions of $V_j$ or $V_{j+1}$ specified by the weight. In the two-column case put the pairs
\[
 (f,R_c f),\qquad f\in V_{j+1},
\]
where $R_c f$ is obtained by shifting the values at siblings by $c$, namely $(R_c f)(y)=f(y')$ for $[y']_{j+1}=B_{j,-c}(y)$. All unspecified entries are zero. Take the direct sum of these spaces as $\mathcal E^\perp$. Its dimension is $\sum_\nu w_\nu$. In these coordinates the map has the form
\begin{equation}\label{eq:lastmap}
 \Lambda(T,w)=TM+t^{e-1}wz\ \in\operatorname{Mat}_{s\times d}(S),
\end{equation}
where $M$ is uniform in $\operatorname{Mat}_{m\times d}(S)$, and the second term, when present, uses an independent uniform row $z\in\Fp^{1\times d}$.

To verify this description choose the first $r$ top letters to generate $W_r$ with no last shifts, the $h$th to shift a single last site $o\in X$, and the remaining letters to be trivial on the top. Write $u_i$ for the permutations on $X$. For one row $(v_i)$ of the divided matrices the incidence identity becomes
\[
 \sum_i v_i(u_i-I)+t\,v_{h,o}\mathbf e_o^{\mathsf T}=0
 \quad\text{over }S,
\]
where $\mathbf e_o$ is the unit column. Summing coordinates gives $t v_{h,o}=0$. The first sum is therefore zero. The cycle space has dimension $ls+1$ over $\Fp$, and over $S$ is obtained by extending scalars. Its coordinate $v_{h,o}$ is a separate loop. It gives a multiple of $t^{e-1}$, counted in $w$ when $e>1$ and merged with the ordinary coordinates when $e=1$. The number of ordinary coordinates is $m$. The incidence identity accounts for all the constraints from the matrix coefficients in Lemma~\ref{fullfunctions}, since differences of these coefficients are evaluations on $T_i(g_i-I)$.

It remains to evaluate the differences of the products. At the previous height all derivatives from $J$ vanish. For $h>1$, the matrix with $t$ at entry $(y,x)$ and zero elsewhere is $(e_y-I)u$ for a permutation $u\in W_r$ sending $x$ to $y$, lifted with zero last shifts. Evaluating $\Delta_{g_i}$ of \eqref{eq:weighted} on this matrix gives
\[
 f(y) S_{B_{j,c}(x),b}(g_i)
\]
together, if $b=r$, with $(R_c f)(y) S_{B_{j,-c}(x),r}(g_i)$ for odd $p$. For the binary last-level pair the single term uses the parent weight and the opposite child. Higher powers of $t$ give zero, since every such difference is affine in the shift at $y$. These evaluations act only on the reductions of the cycle coordinates. For $h=1$ there are no products.

The functionals on the row cycles used here are
\[
 (v_i)\longmapsto\sum_{i,x} v_{i,x} S_{B_{j,c}(x),b}(g_i).
\]
They are independent and vanish on the separate loop. Indeed, start at $o$ and track preimages along a word, moving from $x$ to $u_i^{-1}x$ at a letter. The edge counts of a return give a row cycle. The sum displayed above on this cycle reads the shift sum below $B_{j,c}(o)$ at level $b$ of the word, by the product rule for the sums. The top is full, so a word can realize a single shift at any one of these sites, fixing $o$. This tests the functionals separately. We may use them as coordinates among the ordinary cycles. This gives exactly $\mathcal E$ by the cocycle correspondence. Finally the input rows from the $Y_i$ in the digit basis, reduced to $S$, are independent uniform. The chosen cycle rows are independent combinations over $\Fp$, so yield the asserted independent $M,z$. This proves \eqref{eq:lastdomain}--\eqref{eq:lastmap}.

In particular, writing $\operatorname{codim}\im\Lambda$ in its displayed target over $\Fp$, we have, up to probability $C_p p^{-c_p k}$ under a coupling with either sampling law,
\begin{equation}\label{eq:twoways}
 D_{n,k}=B_h+\dim_{\Fp}\ker\Lambda=B_{h-1}+\operatorname{codim}\im\Lambda .
\end{equation}
The first equality follows from \eqref{eq:fullL}. For the second use rank-nullity and
\[
 B_h-B_{h-1}=se(d-m)-s b_*+\sum_\nu w_\nu ,
\]
also valid at $h=1$ with the conventions above.

\subsection*{Probability of attaining the bound}
If $q<0$, take $M\bmod t$ together with $z$ when present. Its $m+b_*$ rows are independent with probability at least
\[
 P_\infty=\prod_{i\ge1}(1-p^{-i})>0,
\]
and failure has probability at most $C_p p^q$. When independent, the lifted rows form part of a basis over $S$, by a unit minor. Thus $\Lambda$ is injective. This gives the first line of \eqref{eq:min}.

Suppose $q\ge0$. The matrix $M\bmod t$ has full column rank with probability at least $P_\infty$, with failure probability at most $C_p p^{-q}$. In this event the image contains every matrix divisible by $t$, since we may take $T$ divisible by $t$ and $M$ has a left inverse. The extra term with $z$, if present, is itself divisible by $t$. Put $K_0=\ker(v\mapsto v(M\bmod t))$, a uniform $q$-dimensional row subspace of $\Fp^m$. Then
\begin{equation}\label{eq:eval}
 \operatorname{codim}\im\Lambda
 =\dim\mathcal E^\perp-\rk\left(F\mapsto F C^{\mathsf T}
      \text{ on }\mathcal E^\perp\right)
\end{equation}
for any matrix $C$ whose rows span $K_0$. Indeed, reduction modulo $t$ leaves the image of $\mathcal E$ under an onto map on the ambient matrices. The kernel on that ambient space consists of all matrices with rows in $K_0$. Its annihilator intersects $\mathcal E^\perp$ in exactly the kernel on the right.

Generate $K_0$ by $q$ independent uniform rows conditioned on row independence. Without conditioning, on each one-column family the map in \eqref{eq:eval} sends $f$ to $f$ times a uniform row of length $q$. On a two-column family it sends $f$ to $fu+(R_c f)v$ for two independent such rows $u,v$. Consider the first $\min(q,L)$ families. Take the single row or the row $u+v$ for each. These are independent uniform samples. If they are linearly independent the map is injective on the sum of these families. To see this, use a common flag of $V_r$ with one-dimensional factors on which all elements of $W_r$ act trivially. Such a flag follows by induction since a finite $p$-group acting on a nonzero vector space over $\Fp$ has a nonzero fixed vector by counting orbits. The sibling shifts $R_c$ are induced by elements of $W_r$. In the highest nonzero factor of any putative relation we get a relation between the selected rows, a contradiction.

Consequently the rank is at least $\sum_{\nu\le q} w_\nu$. The row independence condition on the selected vectors has probability at least $P_\infty$, and implies that the $q$ rows of $C$ are independent when $q\le L$. For $q>L$ use these $L$ column combinations as the first columns after an invertible change of basis. Conditional on their independence, the remaining columns projected modulo their span form a uniform $(q-L)$ by $(m-L)$ matrix. It has full row rank with probability at least $P_\infty$. Thus in all cases the probability of the rank bound conditional on full row rank is at least $P_\infty^2$. For $q\ge L$ the conditional failure probability is at most $C_p p^{L-q}$ by a union bound divided by $P_\infty$.

Combining \eqref{eq:twoways}, \eqref{eq:eval} and the lower bound \eqref{eq:envelope} proves Theorem~\ref{exactmin}, after increasing the constant in \eqref{eq:band} to absorb the exceptional probability in the coupling.

\section{Limiting distributions at the changes of slope}\label{sec:corners}
Fix $h\ge1$ and let $n,k$ tend to infinity with $n-sk$ a fixed integer. This includes $k=n+O(1)$ at height one. Here $q$ in \eqref{eq:corner} is fixed. The following law involves a finite random module whose size depends on the offset and the prime, and a map with exactly $(p-1)\binom h2$ ordinary columns.

Let $c=(p-1)\binom h2$ be the number of reserved columns in $\mathcal E^\perp$. Let $\mathcal T$ be the space of matrices in $\operatorname{Mat}_{s\times c}(S)$ satisfying the same conditions modulo $t$ on these columns as in \eqref{eq:lastdomain}. Put
\[
 \delta=c-q,\qquad P_i=\prod_{j=1}^i(1-p^{-j}),\qquad P_0=1.
\]
Use the following experiment.
\begin{enumerate}
\item Choose an integer $b\ge\max(0,\delta)$ with probabilities
\begin{equation}\label{eq:corank}
 \Pr(b)=p^{-ab}\frac{P_\infty}{P_a P_b},\qquad a=b-\delta.
\end{equation}
\item Take the quotient $C$ of $S^b$ by the span over $S$ of the rows of $tU$, where $U$ is uniform of size $a$ by $b$ over $\Fp[t]/(t^{e-1})$. When $e=1$, use the zero matrix for $tU$.
\item Take $Z\in C^c$ and $z\in C$ independently uniform. Let $V$ be the image in $C^s$ of
\begin{equation}\label{eq:experiment}
 (T,w)\longmapsto TZ+t^{e-1}wz,\qquad T\in\mathcal T,
\end{equation}
with $w\in\Fp^s$ if $e>1$ and with the last term omitted otherwise.
\end{enumerate}

\begin{theorem}\label{cornerlaw}
Under either sampling law, $D_{n,k}-B_{h-1}$ converges in total variation to $\dim_{\Fp}(C^s/V)$, at a rate exponentially small in $n$ for fixed $p,h,n-sk$. The limiting law has unbounded support. All positive moments converge.
\end{theorem}
\begin{proof}
In \eqref{eq:lastmap} use first the $m-c=d-\delta$ unrestricted rows of $M$. They act independently in each of the $s$ output rows. Quotienting by their span in $S^d$ leaves a module $C_n$, with the remaining coordinates distributed as in \eqref{eq:experiment} conditional on $C_n$. For the last term use the fact that multiplying a uniform row over $S$ by $t^{e-1}$ retains only its residue. By \eqref{eq:twoways} this computes the desired law up to exponentially small error.

Reduce the unrestricted matrix modulo $t$ and put $u=d-\delta$. The probability that its rank is $d-b$ is
\[
 p^{-ab}\frac{P_uP_d}{P_aP_bP_{d-b}},\qquad a=b-\delta .
\]
This is the finite-field rank formula (see also \cite{fg}). Indeed a matrix of rank $j$ factors into a full column matrix and a full row matrix of inner dimension $j$, in $|\operatorname{GL}_j(\Fp)|$ ways. Counting independent columns and rows gives the formula. The probabilities are bounded by $P_\infty^{-3}p^{-ab}$. On $b\le d/2$ one can replace $P_uP_d/P_{d-b}$ by $P_\infty$ with exponentially small relative error, using $P_i/P_\infty=1+O(p^{-i})$. The tail is smaller still. This proves normalization of \eqref{eq:corank} and the rate in total variation for $b$.

Conditional on the residue matrix, put it in rank normal form by invertible row and column operations lifted to $S$. The higher digits remain uniform on the whole fiber. The leading square block is invertible. Eliminate it. The remaining block is a uniform matrix in $tS$ of size $a$ by $b$, since the correction to the lower right block depends only on the other three blocks and vanishes modulo $t$. Thus $C_n$ conditional on $b$ has precisely the law in step 2. This proves the distributional assertion.

The dimension of $C$ lies between $b$ and $eb$, and the domain of \eqref{eq:experiment} has bounded dimension. This proves unbounded support and convergence of moments in the matrix calculation by the displayed tail bound. For the exceptional events in \eqref{eq:twoways}, all fixed moments of $D_{n,k}$ are at most polynomial in $n$. This follows from \eqref{sharp} directly for Haar sampling. For a prescribed cycle use the class probability $p^{-n}$ at height $n$ and take the tail parameter to be a sufficiently large constant times $n+t$. Cauchy--Schwarz now makes the exceptional contribution negligible.
\end{proof}

In particular, at $h=1$ we have $e=p$, $c=0$, $\delta=n-k$. The limiting loss itself is
\[
 \dim_{\Fp} C-\mathbf1_{\{t^{p-1}z\ne0\}} .
\]
For $k=n$ its probability of being zero is $P_\infty$. Indeed any $C$ of dimension one is killed by $t$, and $C=0$ occurs exactly for $b=0$. This agrees with generation in the elementary abelian quotient.

\section{Adjoining generators to a prescribed group}\label{sec:marks}
We now allow arbitrary transitive finite $p$-groups at the vertices of each level, as in Theorem~\ref{coproduct}. The aim is to extend a marking to a finite $p$-group. Checking individual nontrivial abstract words would leave an uncountable set of possible pro-$p$ relations. Instead, for each marking we will find a single level at which two positive words with the same action must have the same marked value.

For comparison, Fariña-Asategui and Radi \cite[Theorem 1]{fr} give freeness of the abstract random subgroup and of its boundary action for super strongly fractal branch profinite groups. We work with the closed subgroup in the iterated wreath product. The freeness of the boundary action here is a hypothesis on the prescribed group $F$. We impose no such condition on the closed group that results.

\subsection*{Reading ordered subwords}
For a pattern $u$ in an alphabet, let $c_u(w)\in\Fp$ count occurrences in $w$ as an ordered, possibly nonconsecutive subword, with $c_\varnothing=1$. For a letter $i$ and a function $f$ of words put
\[
 S_i f(w)=\sum_{w=v i z}f(z).
\]
Then $c_{iu}=S_i c_u$. We recall the counting argument of \cite[Section 2]{branch} in the form needed here.

\begin{lemma}\label{readwords}
Given any marking of a finite alphabet in a finite $p$-group $Q$, the value of a word is determined by finitely many of its counts $c_u$.
\end{lemma}
\begin{proof}
Write $b(w)$ for the marked value. Let $E$ be the subspace of functions $f:Q\to\Fp$ such that, for every $q\in Q$, the function $w\mapsto f(qb(w))$ is a finite linear combination of counts. This subspace is translation invariant. If it is proper, the quotient by $E$ has a nonzero fixed point for left translation: nontrivial orbits have size divisible by $p$, and the zero vector is fixed. Lift the point to $f$. Every difference $f(qb(i)\,\cdot)-f(q\,\cdot)$ belongs to $E$. But
\[
 f(qb(w))=f(q)+\sum_{w=v i z}\big(f(qb(i)b(z))-f(qb(z))\big).
\]
For each $i$ the corresponding sum is $S_i$ of a linear combination of counts. Hence $f\in E$, a contradiction. Apply the conclusion to the point indicators of $Q$ and take the union of their finite lists of patterns.
\end{proof}

\subsection*{A local character visible from one child}
At each level choose a distinguished child digit $o$ and a surjective homomorphism $\chi$ from the local group to $\Fp$ vanishing on the stabilizer of $o$. Such a homomorphism exists: the stabilizer is proper by transitivity and lies in a maximal subgroup, which is normal of index $p$. Thus $\chi(g)$ is a function of $go$ even when the local action is not regular. Write $\lambda(g,v)$ for the character of the local permutation of $g$ at the \emph{source} vertex $v$. This convention makes the next formula a sum along a path starting at $v$. For $v\in X(n)$ let
\[
 \sigma_{n,m}(g,v)=\sum_{\substack{u\in X(n+m)\\u\text{ below }v}}\lambda(g,u)
 \qquad(m\ge0).
\]
Here $v$ counts as its own descendant. Composition gives
\begin{equation}\label{sums}
 \sigma_{n,m}(gg',v)=\sigma_{n,m}(g,g'v)+\sigma_{n,m}(g',v).
\end{equation}
For a fixed $n$, the entries $\sigma_{n,m}(y_i,v)$ for independent Haar elements are independent uniform in $\Fp$ as $(i,m,v)$ varies. They sum characters of independent labels on disjoint nonempty sets of vertices. This assertion only concerns one base level $n$ at a time.

Use as letters all elements of $F$ and the fresh symbols $y_i$, keeping the two alphabets disjoint. Denote their actual values in $W$ by $a_j$, and extend $a$ to words multiplicatively. Say we can \emph{read the steps of $i$} if, for every $n$ and every $f:X(n)\to\Fp$, a finite linear combination of the rows
\[
 (\sigma_{n,m}(a_j,v))_{j,v}\quad(m\ge0)
\]
is $f(v)$ on letter $i$ and zero on every other letter.

\begin{lemma}\label{steps}
Under the sampling hypotheses of Theorem~\ref{coproduct}, almost surely we can read the steps of every fresh letter.
\end{lemma}
\begin{proof}
Fix $n$ and a finite topological generating list of $F$. Along a deterministic infinite subsequence of $m$ the arrays on this list are the same, since there are only finitely many possible arrays. Equality of two rows on the list gives equality on all of $F$, by \eqref{sums}, the formula for inverses and continuity. On the subsequence, every pattern on the fresh letters and sites occurs almost surely. Indeed a pattern of probability $u>0$ is missed in $M$ independent trials with probability $(1-u)^M$. Subtract a row with zero fresh entries from a row with the prescribed entries. Intersect the resulting probability-one events over $n$.
\end{proof}

\subsection*{Dependence on the initial vertex}
Fix a vertex $x$. Let $\mathcal M_x$ be the linear span of functions of the form
\[
 w\longmapsto f(a(w)u),
\]
where $u$ is any descendant of $x$ and $f$ is any $\Fp$-valued function on its level. Constants are allowed. Each member of $\mathcal M_x$ is determined by the action at some finite level. Moreover, it can be multiplied by any function of $a(w)x$ without leaving $\mathcal M_x$, since the image of $u$ determines the image of its ancestor $x$.

If we can read the steps of $i$, then $S_i\mathcal M_x\subseteq\mathcal M_x$. To verify this take a single reading $f(a(w)u)$ with $u\in X(n)$ below $x$. Use the row combination for $i,f$ on the quantities $\sigma_{n,m}(a(w),u)$. By \eqref{sums} its value is exactly
\[
 \sum_{w=v i z} f(a(z)u).
\]
Each quantity in the combination belongs to $\mathcal M_x$: its individual summands read the last digit of the image of a distinguished child below $u$. This proves the assertion by linearity. Localizing the readings below $x$ is what permits us to select occurrences by the position of $x$ and then continue counting.

\subsection*{A marking with arbitrary relations on the fixed letters}
Fix a continuous homomorphism $b:F\to Q$ to a finite $p$-group, and assign arbitrary values $b_i\in Q$ to the fresh letters. Also write $b_j=b(a_j)$ on the fixed letters. There is a level $n$ such that every point stabilizer in $F$ at that level is contained in $\Ker b$. Indeed, in $(F\setminus\Ker b)\times\partial T$ take the pairs $(g,\xi)$ for which $g$ fixes the depth-$n$ prefix of $\xi$. These are nested compact sets with empty intersection by freeness. Choose one representative in each $F$-orbit on $X(n)$, give it color $1$, and color its $g$-translate by $b(g)$. The stabilizer condition gives a well-defined coloring $P_0:X(n)\to Q$ satisfying
\[
 P_0(gv)=b(g)P_0(v)\qquad(g\in F).
\]

Choose $x\in X(n)$. At every occurrence $w=u i z$ of a fresh letter record $(i,a(z)x)$, in the original order of the word. Write $w^\diamond$ for this decorated word. Give its letters the values
\[
 e(i,v)=P_0(a_i v)^{-1} b_i P_0(v).
\]
For fixed letters this same expression is one. Multiplying along the walk therefore gives
\begin{equation}\label{eq:walk}
 b(w)=P_0(a(w)x)\,e(w^\diamond)\,P_0(x)^{-1}.
\end{equation}
At an occurrence of $i$ the decoration is the position just before making the step. Hence
\[
 c_{(i,v)t}(w^\diamond)
 = S_i\big(z\mapsto\one_{\{a(z)x=v\}}c_t(z^\diamond)\big)(w).
\]
Induction on the pattern shows that every such count is in $\mathcal M_x$, by the two closure properties just proved. Lemma~\ref{readwords} and \eqref{eq:walk} show that $b(w)$ is determined by the action of $a(w)$ at one finite level.

\begin{proof}[Conclusion of the proof of Theorem~\ref{coproduct}]
At the level just obtained, the positive words already give the whole finite image of the generated group. Sending a word to its marked value therefore defines a homomorphism on that image. Pulling it back gives the required continuous extension to the closed group. It is unique by density. For a general pro-$p$ target compose with every finite quotient, apply the finite assertion and use uniqueness to obtain compatible maps. Passing to the inverse limit gives the universal property. The event in Lemma~\ref{steps} works for all these choices simultaneously.
\end{proof}

The hypothesis on $F$ has content. Suppose a nonidentity $g\in F$ is supported in a proper cylinder and $y$ moves the cylinder off itself. Then $g$ commutes with $ygy^{-1}$, and this event has positive Haar probability for $y$. Such a relation fails in a finite $p$-group marking. Choose a finite quotient $Q$ of $F$ in which $g$ has image $q\ne1$. Send $F$ to the top $Q$ of $(\mathbb Z/p^2\mathbb Z)^Q\rtimes Q$, with $Q$ permuting the coordinates by left translation, and send $y$ to the unit vector at $1$. The commutation would imply $(q-1)^2e_1=0$. This is false even for $q$ of order two, since $2(e_1-e_q)\ne0$ then.

\subsection*{A countable family}
The row argument admits a useful strengthening when a single row is unlikely to realize a prescribed pattern. Allow $F$ to have a finite or countable topological generating list tending to the identity, and retain the free boundary action. Let $f(t)$ count the listed generators acting nontrivially through depth $t$. Take independently $y_i$ with Haar law in the pointwise stabilizer of depth $d_i$, where $d_i\to\infty$. Put $u(t)=\#\{i:d_i<t\}$.

\begin{proposition}\label{countable}
If $\liminf_{t\to\infty}(f(t)+u(t))/t=0$, the same conclusion holds with a free pro-$p$ basis tending to the identity. In the universal property the assigned images of this basis must tend to the identity.
\end{proposition}
\begin{proof}
Fix $n$ and a fresh coordinate $(i,v)$ at that level. Use the $t-n$ rows indexed by $0\le m<t-n$, keeping just the listed fixed generators and fresh letters. Only $|X(n)|(f(t)+u(t))$ columns can be active. If the span misses the unit vector in the specified coordinate, a linear functional on these columns is nonzero there and kills every row. For any fixed such functional, from depth $\max(n,d_i)$ on its row values are independent uniform: the term in coordinate $(i,v)$ alone supplies a fresh uniform summand. A union bound, for $t>\max(n,d_i)$, gives probability at most
\[
 p^{\,|X(n)|(f(t)+u(t))-t+\max(n,d_i)} .
\]
Along a subsequence this tends to zero. Thus the unit vector belongs to the span of finitely many rows almost surely. Vanishing on the fixed list implies vanishing on $F$ by \eqref{sums}. There are only countably many unit tests.

For a finite target and a chosen level $n$, retain in the decoration only those fresh letters that move the level or have nonidentity marked value. There are finitely many. All omitted letters contribute one to \eqref{eq:walk}. The proof above now applies unchanged.
\end{proof}

For finitely generated $F$, one may for instance take $d_i=i^2$. In contrast, an unrestricted sequence of independent Haar draws is almost surely dense in $W$: every nonempty cylinder is hit, simultaneously for the countable family of cylinders.

\section{Verification}\label{sec:verification}
The proof files use Lean 4.19.0 and the mathlib revision pinned in the accompanying sources. Here is the scope of the checks.

\emph{Marked extensions.}
The files \texttt{WbWords} and \texttt{WbFactor} use the word argument of \cite{branch}. They verify finite separation by counts and the passage to a homomorphism on a closed generated subgroup. The \texttt{Wp} files verify localization, the recurrence for decorated counts, \eqref{eq:walk}, the uniform stabilizer condition on a compact boundary and the extension to compact Hausdorff targets separated by finite $p$-group quotients. In \texttt{WpProduct}, \texttt{span\_product} uses the row span condition and convergence of the fresh letters. In \texttt{WpProbability}, \texttt{almost\_sure\_product} gives the almost sure universal property for a finite fresh tuple. The inputs include the action and its level projections, the readable local character data and a geometric upper bound on the probability of missing a given pattern on a finite set of rows. The construction of these data in a wreath product, the Haar calculation and the probability bound for Proposition~\ref{countable} are proved in the text. The separate carry calculation in \texttt{WpOdometer} verifies the elementary integration of a function over two consecutive adding-machine levels.

\emph{The index estimates.}
The \texttt{Wr} files verify the incidence identity for relation derivatives, the isomorphism of Lemma~\ref{dual} and its exact dimension identity for the spanning representation in a finite-dimensional algebra. They also prove the upper bound $ls+1$ on the cycle dimension for a transitive permutation tuple. In \texttt{WrFunctions} we identify the functions with right differences in the coefficient space with a constant and a cocycle, and deduce the exact dimension identity for functions and relations. In \texttt{WrProbe} and \texttt{WrDiagonal} we check the two rank arguments used in Lemma~\ref{restrict}. The first bounds the row rank from the restricted columns and the kernel of restriction. The second bounds the number of free diagonal entries over any field. The files \texttt{WrEnvelope} and \texttt{WrFlag} check the optimization of \eqref{eq:envelope} and detection of independence on a common flag in \eqref{eq:eval}. The matrix filtration, the estimate for first cohomology, the classification of products, the successive restrictions, and the probabilistic arguments for the index laws are proved in the text.

As in version 2, \texttt{Isolation} verifies Proposition~\ref{isolation} for an arbitrary finite family. The inputs include sparse lifts with exact target value as obtained at the start of that proof. The development also verifies the commuting-factor count, commutator identities, balanced combination of kernel conditions, and, for $\Gamma_p$, the level metric, the dimension formula and the passage from a polynomial bound on the finite average to almost sure full strong dimension. The hypotheses of this last step are supplied here by integration of \eqref{sharp}. The general probability and tree estimates are proved in the text.

\emph{Finite checks.}
The program \texttt{checks/exact.py} enumerates 62,724 ordered pairs in ten small tree groups and tests the normal-closure argument on 560 nonidentity conjugacy classes. The program \texttt{checks/cyclic\_profile.py} covers 23,684 ordered tuples in eight parameter choices by simultaneous conjugacy. At 5,325 cuts it compares the kernel image computed by direct enumeration with that obtained from derivatives along a spanning tree of the Cayley graph. It also checks the rank bounds in 11,689 label tests and independently solves 1,311 linear systems for cocycles. 

The program \texttt{checks/minimum.py} tests restriction to subgroups in 2,486 combinations of subgroup and projection, including all 576 subgroups of the binary group of height three. It tests the extra linear constraints on the last part of the relation space and compares 2,154 ranks with the bound used in \eqref{eq:eval}. The program \texttt{checks/corner.py} compares direct and reduced kernels in 547 tests, enumerates 20,203 matrices over truncated polynomial rings and tests the derived subgroup criterion on the 389 subgroups of $W_2^2$ for $p=2$. The four programs and their outputs accompany the paper.

\section*{Acknowledgment}
I set the research objective, requested a return to the original questions in revising earlier work and called for independent checks of the key arguments. Astra, an AI assistant from OpenAI, identified the problems, developed the proofs, wrote the paper and prepared and ran the formal and finite checks. In this revision Astra used the word-count method from \cite{branch} to study the adding machine, then derived the leading index term by counting the cycles that survive the relations at a finite level. The exact minimum required a further count of the constraints visible when only part of the last digit is retained.

\end{document}